\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[textwidth=5.88in,textheight=8.60in,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{links}{RGB}{13,65,91}
\usepackage[colorlinks=true,allcolors=links,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={Anthony Andiles},
 pdftitle={Integrality and instability in the filling area problem},
 pdfsubject={Metric geometry and geometric measure theory},
 pdfkeywords={filling area, hemisphere, rectifiable currents, injective hull}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathbb H}
\newcommand{\X}{\mathcal X}
\newcommand{\M}{\mathbf M_{\mathrm{ir}}}
\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\PP}{\mathcal P}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dif}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\res}{\mathbin{\vrule height 1.3ex depth 0pt width .09ex\vrule height .09ex depth 0pt width .8ex}}
\newcommand{\push}{_{\#}}
\newcommand{\br}[1]{[\![#1]\!]}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\norm}[1]{\left\|#1\right\|}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\spt}{spt}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\Real}{Re}
\newcommand{\dlink}[1]{\href{https://doi.org/#1}{\textup{doi:}\,\nolinkurl{#1}}}
\title[Integrality and instability in the filling area problem]{Integrality and instability\\in the filling area problem}
\author{Anthony Andiles}
\date{}
\begin{document}
\begin{abstract}
In the injective hull of the circle of length $2\pi$, the round
hemisphere is a strict local minimizer of inscribed Riemannian area
among integral currents with a fixed boundary collar. The area excess
controls the integral of squared distance to the hemisphere and the
square of the flat distance. For every proper round cap the analogous
result holds without fixing a collar. We prove Z\"ust's spherical
kernel inequality with a sharp Fourier remainder. A weighted square
identity for the Hilbert transform controls the Jacobian of a
projection onto the hemisphere. This gives a mass bound for real
fillings without a collar and the optimal quadratic error for a fixed
collar. We give an alternative construction of the rational instability
proved by Peng and Wu. The saving is comparable to the squared flat
distance. The construction also yields smooth connected orientable
surfaces filling many positively oriented copies of the circle with
area per copy strictly below $2\pi$.
\end{abstract}
\maketitle
\section{Introduction}\label{intro}

A round hemisphere can lose area under arbitrarily small variations
with rational coefficients, even if one fixes a collar of its boundary.
Peng and Wu proved this in their recent work on rational fillings
\cite[Corollary B]{PW}. We show that imposing integer
multiplicities restores strict local minimality for the same boundary,
collar and area functional. The distinction is quantitative. Above
almost every point with more than one sheet, the projected area density
is at least $3/2$. The main issue is to estimate how much area the
remaining sheets can save.

The surface problem goes back to Gromov \cite[\S 2.2]{Gro}.
Suppose a compact connected orientable Riemannian surface has one
boundary component of length $2\pi$ and every pair of boundary points
is as far apart in the surface as on the boundary. Must the surface
have area at least $2\pi$? The unit hemisphere realizes this value.
Pu's inequality \cite{Pu} gives the disk case, and Bangert, Croke,
Ivanov and Katz \cite{BCIK} proved the genus-one case. The comparison
here is local and independent of topology. The unrestricted
one-boundary problem remains open.

\subsection{The change of coefficients}
Write $\T=\R/2\pi\Z$ with the shorter-arc metric. We use the centered
model of its injective hull
\[
 \X=\{ f\colon\T\longrightarrow\R\,:\ \Lip f\le1,\
                   f(x+\pi)=-f(x)\},
 \qquad d(f,g)=\norm{f-g}_\infty .
\]
For $e_x=(\cos x,\sin x,0)$, embed the closed northern unit hemisphere
$\HH$ by
\[
 G(y)_x=\arcsin(y\cdot e_x)=\pi/2-d_{\mathbb S^2}(y,e_x).
\]
Let $S=G\push\br{\HH}$, $\Gamma=\partial S$ and
$\mathcal C=\spt\Gamma$. Unless otherwise specified the currents below
are rectifiable two-currents in $\X$ with boundary $\Gamma$. Write
$\mu_T$ for inscribed Riemannian mass measure, $\M(T)$ for total mass
and $\F$ for the flat norm in $\X$ with real coefficients. Set
\[
 \rho(f)=\dist(f,G(\HH)),\qquad
 \D(T)=\int\rho^2\dd\mu_T,\qquad
 h(T)=\max_{f\in\spt T}\rho(f).
\]
For $0<r<\pi/2$ the collar condition is
\begin{equation}\label{collar}
 T\res N_r=S\res N_r,\qquad
 N_r=\{f\in G(\HH):\dist(f,\mathcal C)<r\}.
\end{equation}
Only the portion of the collar in the model surface is prescribed.
Additional sheets off that surface may approach the boundary.

\begin{mainthm}[Local comparison]\label{A}
For each $r$ there are $c_r,\delta_r>0$ such that every integral
current satisfying \eqref{collar} and
$\min\{\F(T-S),\D(T)\}<\delta_r$ satisfies
\begin{equation}\label{positive}
 \M(T)-2\pi\ \ge\ c_r\big(\D(T)+\F(T-S)^2\big).
\end{equation}
In particular equality in $\M(T)\ge 2\pi$ implies $T=S$.
\end{mainthm}

In fact the comparison holds for each proper round cap with its own
boundary and no prescribed collar. The ambient space can still be
the full hull. See Theorem~\ref{cap} and its intrinsic surface
consequence, Corollary~\ref{intrinsic}. For real coefficients we
obtain a sharp bound on the possible saving.

\begin{mainthm}[Quadratic error and its realization]\label{B}
Every real filling satisfying \eqref{collar} obeys
\begin{equation}\label{negative}
  2\pi-\M(T)\le C_r\D(T).
\end{equation}
In particular $\M(T)\ge2\pi-C'_rh(T)^2$. For some
$r_*>0$ and every sufficiently small $\eps>0$ there is a rational
current $T_\eps$ with
\[
 T_\eps=S\ \text{on }\{f\in\X:\dist(f,\mathcal C)<r_*\},
 \qquad h(T_\eps)\le C\eps,\qquad
 \M(T_\eps)<2\pi-\pi\eps^2 .
\]
One has $\D(T_\eps)\asymp\eps^2$ and $\F(T_\eps-S)\asymp\eps$.
\end{mainthm}

Z\"ust \cite[Theorem 1.2]{Zu} proved the lower bound
$2\pi-C_{r,\xi}h^\xi$ for $1<\xi<2$. The estimate with exponent two
also holds in his general ambient space, as shown in
Corollary~\ref{generalambient}. The failure of $o(h^2)$ already
follows from \cite{PW}. In particular, the negative answer to
\cite[Question 1]{Zu} on real fillings is due to Peng and Wu.

We give a construction to exhibit the size of the variation in flat
norm and to realize the saving by smooth surfaces. It shares with
\cite{PW} the use of rational winding on successive annuli. Our choice
of the perturbation solves a system of equations to second order
simultaneously for every distance coordinate. It permits a constant multiple of the
Euclidean metric on each disk used to join the phases. The relevant coefficient
in the area formula is then a sum over jumps of the winding speed.

\begin{maincor}[Many boundary components]\label{smooth}
There are $\eta>0$ and $q_0$ such that for every integer $q\ge q_0$
there is a smooth compact connected oriented Riemannian surface $M$
with $q$ boundary components, parametrized positively at unit speed
by $\gamma_i\colon\T\to\partial M$, such that
\[
 d_M(\gamma_i(x),\gamma_j(y))\ge d_\T(x,y)\quad\text{for all }i,j,x,y,
 \qquad
 \area(M)\le q(2\pi-\eta).
\]
\end{maincor}

Each boundary circle thus preserves distances, and the same lower
bound applies even across different components. Pushing the surface current into the hull by the extension in
Section~\ref{prelim} and dividing by $q$ gives a rational filling
of one circle. Division by $q$ need not preserve integrality. Whether the two unrestricted infima differ remains open.

\subsection{A scalar inequality and the projection}
Z\"ust's second question \cite[Question 2]{Zu} concerns a function
of two boundary variables associated to a single profile. For
$f\in\X\setminus\mathcal C$, write $u_x=\sin f_x$ and
$c=\cos(x-y)$. The kernel in centered coordinates is
\begin{equation}\label{kernel}
 p_f(x,y)=
 \frac{1-c^2-u_x^2-u_y^2+2cu_xu_y}
      {(1-c^2)(1-u_x^2)(1-u_y^2)} .
\end{equation}
We disregard pairs with $x-y\in\pi\Z$. Write $\E$ for integration
against probability arclength in each indicated variable and use
$\widehat u(n)=\E_x u_x e^{-inx}$. Define
\[
 \Delta(f)=1-\E_{x,y}p_f(x,y)
          =1-\frac{2}{\pi^2}\int_0^\pi\!\int_x^\pi
                                      p_f(x,y)\dd y\dd x
\]
by symmetry and separate $\pi$-periodicity. We set $\Delta=0$
on $\mathcal C$.

\begin{mainthm}[Kernel and mass]\label{kernelthm}
For every $f\in\X\setminus\mathcal C$,
\begin{equation}\label{rem}
 \Delta(f)\ge 2\sum_{|n|\ge2}(|n|-1)|\widehat u(n)|^2 .
\end{equation}
The constant $2$ is optimal. Equality holds precisely for
$f\in G(\HH)\setminus\mathcal C$, where both sides vanish. For every real filling, with no
collar condition, one has
\begin{equation}\label{universal}
 2\pi-\M(T)\le C\int_\X\Delta(f)\dd\mu_T(f).
\end{equation}
\end{mainthm}

In particular the triangular integral is at most $\pi^2/2$ with
the proposed equality case. The scalar inequality and the existence
of smaller real fillings are compatible. The deficit in
\eqref{universal} controls how much area a projection can add. It
need not vanish on the support of a filling.

\subsection{Outline}
We first construct a Lipschitz projection $\PP$ from $\X$ onto
$\HH$ by cancelling a first angular moment in the unit tangent circle.
Projection methods for minimal fillings go back in particular to
Burago and Ivanov \cite{BI}. In our setting the derivative involves
a trace-free matrix $K$ determined by a third harmonic. The signed
Jacobian $J$ satisfies
\[
         1-J=Q-\norm K_{\op}^2 J,\qquad Q\ge0,\qquad |J|\le2 .
\]
Section~\ref{scalar} proves a weighted square identity for
$\Delta$. Keeping its weights controls $K$ uniformly up to the rim.
Discarding them gives the sharp Fourier inequality.

For an integral current the projected multiplicities sum to one over
the cap. Outside a set whose area is bounded by the corrected excess,
each fiber consists of a single positively oriented sheet. We take
signed sums of the profile errors over \emph{all} regular sheets.
Their distributional derivatives contain the contributions of
singular sheets as well. In central projection coordinates this gives
a family of one-dimensional transport equations with a common
symmetric tensor. Section~\ref{transport} proves the estimate that
absorbs the negative term in the Jacobian identity.

Sections~\ref{ansatz}--\ref{assembly} construct the rational
competitors. Section~\ref{grl} uses the variational geometry of
redundant lifts (GRL) to quantify the cost of forcing every label to
close after one circuit. The single-sheet conclusion fails there, since a current
of degree one can distribute its weight among many positively
oriented sheets.

\section{Profiles and rectifiable area}\label{prelim}

\subsection{Coordinates and extensions}
The range of a profile lies in $[-\pi/2,\pi/2]$, by the Lipschitz
inequality at antipodes. Thus $\X$ is compact by equicontinuity.
Distances between two points of $\HH$ are realized by differences of
their distances from some equatorial point. Indeed, take an endpoint
of a great semicircle through them, using continuity for boundary
points. This proves that $G$ is isometric. Orient $\HH$ so that its
boundary has increasing longitude. For $0<R\le\pi/2$ write
\[
 C_R=\{y\in\HH:y_3\ge\cos R\},\qquad
 S_R=G\push\br{C_R},\qquad A_R=2\pi(1-\cos R).
\]
The inequalities at $x$ and $x+\pi$ give
\begin{equation}\label{rimdistance}
 \norm{f-G(e_x)}_\infty=\pi/2-f_x,\qquad
 \dist(f,\mathcal C)=\pi/2-\norm f_\infty .
\end{equation}
In particular only rim profiles attain an endpoint of the range.

We use the description of the injective hull in \cite[\S 2]{Zu},
with distance functions replaced by their complements to $\pi/2$.
Here is the extension property we need. Given a Lipschitz map
$F\colon D\to\X$ on a nonempty subset of a metric space $Y$, let
$L=\Lip F$. For $z\in Y$ put
\[
 v_x(z)=\inf_{z'\in D}\big(F(z')_x+L d_Y(z,z')\big),\qquad
 \widetilde F(z)_x=\tfrac12\big(v_x(z)-v_{x+\pi}(z)\big).
\]
The first expression is $1$-Lipschitz in $x$ and $L$-Lipschitz in
$z$. The second gives an extension to $\X$ with the same bounds.
In particular, an isometric copy of $\HH$ in $Y$ admits an extension
of $G$ to a nonexpanding map on $Y$. A surface satisfying the boundary
condition in the introduction also admits a nonexpanding map to $\X$
with the required trace.

\subsection{Area in charts}
We recall the conventions of \cite[\S 2.1]{Zu}. We use the chart
representation of rectifiable metric currents \cite[Theorem 4.5]{AK}
and metric differentiation and the area formula
\cite{Kir}. A real rectifiable two-current of finite mass is written
as a countable sum of bi-Lipschitz charts $\psi$ on bounded Borel sets
in $\R^2$, with disjoint images up to null sets and signed integrable
multiplicities $\theta$. We reverse coordinates when necessary to take
positive multiplicities. For integral currents we can equivalently
count the set $\{\theta\ge j\}$ once for every positive integer $j$.
The domain $\Omega$ will denote the disjoint union with these copies
counted separately. Each such copy carries unit multiplicity.

At almost every chart point, the metric differential is a norm $N$.
Denote by $\gamma$ the inner product whose unit disk is the ellipse
of largest area in $\{N\le1\}$. This is the convention of inscribed
Riemannian area \cite{Iv}. In particular
\begin{equation}\label{chartarea}
 N(w)\le |w|_\gamma,\qquad
 \dd\mu_T=\psi\push\big(\theta\sqrt{\det\gamma}\dd z\big)
 \quad\text{summed over charts}.
\end{equation}
Here and below we reflect the domain before using a positive density.
The ellipse depends continuously on the norm, by compactness and
uniqueness, so this choice is measurable. Indeed central symmetry
allows centering the ellipse by convexity. Writing it as the image of
the unit disk by a symmetric positive definite matrix, the feasible
matrices form a bounded convex set and the log determinant is strictly
concave. This also proves uniqueness of the centered maximizer. We write $\dif m$ for
the positive measure on the domains in \eqref{chartarea}.
No regularity of the metric $\gamma$ is used. If a Riemannian metric
on a parameter domain bounds its metric differential from above,
its area bounds the mass of the image current. This follows from
inclusion of unit ellipses and the area formula, with rank loss
contributing zero. In particular a map of Lipschitz constant $L$
increases two-mass by at most $L^2$. Cancellation can only reduce
this bound.

For a chart in $\X$, let $f=\psi(z)$. Extend it to the plane as above.
The scalar evaluations $f_x$ have jointly measurable differentials
in $z$ for almost every $(z,x)$, obtained by difference quotients.
At density points of the domain, their covectors satisfy
$|\dif f_x|_\gamma\le1$, since evaluation is nonexpanding. Scalar
differentiability, Fubini and dominated convergence for the normalized
remainders give differentiability into $L^2(\T)$ at almost every
chart point, with the same components. Hence we may differentiate
smooth $L^2$ functionals of profiles on charts. All identities on
the domain are independent of the extensions by density.

\subsection{Degree and flat norm}
If two compactly supported rectifiable two-currents with the same boundary are
mapped by the same Lipschitz map to $\R^2$, their pushforwards in
dimension two agree. Indeed the difference has a signed $L^1$
density by the area formula. Both its distributional derivatives
vanish by the cycle condition, so compact support forces it to be
zero. This argument also applies in a hemisphere by using one
stereographic chart.

We use
$\F(Z)=\inf\{\mathbf M(A)+\mathbf M(B):Z=A+\partial B\}$,
where $\mathbf M$ denotes Ambrosio--Kirchheim mass, the
coefficients are real and the currents are in $\X$. In fixed
dimension this mass and inscribed mass are comparable on rectifiable
currents, by equivalence of the normalized volume densities on
normed spaces \cite[\S 2.1]{Zu}. For bounded Lipschitz
$l,p_1,p_2$ we will use
\begin{equation}\label{flat-test}
 |Z(l,p_1,p_2)|\le
  (\norm l_\infty+\Lip l)\Lip(p_1)\Lip(p_2)\F(Z).
\end{equation}
This follows by testing $A$ and writing
$\partial B(l,p_1,p_2)=B(1,l,p_1,p_2)$.

\section{A projection defined by angular moments}\label{proj}

Write $y=(t\cos\theta,t\sin\theta,\lambda)$ in the open hemisphere,
where $t=\sin r$, $\lambda=\cos r$ and $r$ is colatitude. In the
oriented orthonormal frame of radial and angular directions put
\[
 d_x=(1-t^2\cos^2(x-\theta))^{1/2},\qquad W_x=\lambda/d_x^2 ,
\]
\[
 g_x=\nabla G_x(y)=(z,p)=
 \frac{(\lambda\cos(x-\theta),\sin(x-\theta))}{d_x}.
\]
Here $G_x(y)=G(y)_x$. If $(z,p)=(\cos X,\sin X)$, then
$\dif X=W_x\dd x$. We use $\E_X$ for uniform averaging in this
angle. In particular
\begin{equation}\label{isotrop}
 \E_x W_x=1,\qquad 2\E_x W_xg_x\otimes g_x=\id,\qquad
 W_x=\lambda+\frac{t^2}{\lambda}z^2 .
\end{equation}
The vector and the weight are intrinsically smooth at the pole.
Consider the tangent field
\begin{equation}\label{moment}
 Y_f(y)=2\E_x W_xg_x(f_x-G_x(y)).
\end{equation}

\begin{proposition}\label{project}
For $f\notin\mathcal C$ the field $Y_f$ has a unique zero $\PP(f)$
in the open hemisphere. The resulting map extends to a Lipschitz
map $\PP\colon\X\to\HH$ with $\PP G=\id$. At the zero, set
\[
 b_x=f_x-G_x(y),\qquad
 K=2\E_x b_x\nabla(W_xg_x),\qquad k=\norm K_{\op}.
\]
Then $K$ is symmetric and trace-free,
$\nabla Y_f=K-\id$, and
\begin{equation}\label{kbound}
 k^2\le\frac{1-\lambda}{2(1+\lambda)}\le\tfrac12 .
\end{equation}
\end{proposition}

\begin{proof}
The derivative of $f_x-G_x(y)$ contributes
$-\id$ by \eqref{isotrop}. For $t>0$ one has
\begin{equation}\label{gradientmatrix}
 \nabla(W_xg_x)=\frac{tW_x}{\lambda}
 \begin{pmatrix}3z^3-2z&3z^2p\\ (3z^2-1)p&2z-3z^3\end{pmatrix},
\end{equation}
with differentiation directions in columns. For the first column use
$\partial_r\log W_x=(t/\lambda)(2z^2-1)$ and
$\partial_r p=(t/\lambda)pz^2$. For the second use
$\partial_\theta(z,p)=W_x(p,-z)$ and
$\partial_\theta\log W_x=2t^2zp/\lambda$,
adding the frame derivative $\lambda(-p,z)$ to the derivative
of the components of $g_x$ before dividing by $t$. At the pole the
covariant derivative is zero. At a zero of $Y_f$ the first harmonics
of $b$ in $X$ vanish. This proves symmetry and zero trace and gives
\begin{equation}\label{third}
 K_{11}+iK_{12}=\frac{3t}{2\lambda}\E_X b_x e^{3iX}.
\end{equation}

Assume $t>0$. Let $a=-\partial_x f_x-tp=-\partial_x b_x$.
Integration by parts using $\partial_x p=W_x z$ and
$\partial_x z=-W_xp$ gives $\E_x za=\E_x pa=0$.
By \eqref{isotrop},
$\E_x z^2=\lambda/(1+\lambda)$ and $\E_x p^2=1/(1+\lambda)$.
Consequently
\[
 \E_x a^2=\E_x|\partial_x f_x|^2-t^2\E_x p^2\le\lambda .
\]
The second column of $K$ is $-2\E_x W_xg_x a/t$. Indeed,
$\partial_\theta$ on the components of $W_xg_x$ equals
$-\partial_x$, and the connection term integrates to zero at a
root. Project $W_xz$ and $W_xp$ off the span of $z,p$ in
$L^2(\dif x/(2\pi))$. The two residuals are orthogonal by reflection
and their squared norms are
\[
 \E_x W_x^2z^2-\frac{1}{4\E_x z^2}
 =\E_x W_x^2p^2-\frac{1}{4\E_x p^2}
 =\frac{(1-\lambda)^2}{8\lambda}.
\]
Here one uses \eqref{isotrop} and
$\E_X z^4=3/8$, $\E_X z^2p^2=1/8$.
The norm of either column of a symmetric trace-free two by two
matrix equals its operator norm. Bessel's inequality now gives
\eqref{kbound}.

For existence, in the $X$ coordinate one has
$\cos(x-\theta)=z/(z^2+\lambda^2p^2)^{1/2}$.
As $\lambda\downarrow0$,
$\E_X zG_x(y)\to(\pi/2)\E_X|z|=1$, whereas
$\E_X zf_x\le(2/\pi)\norm f_\infty<1$. Thus the field points
strictly inward on every sufficiently large concentric disk, uniformly
in $\theta$. Each zero has negative definite derivative and index
one. The boundary winding number in a disk chart is one, proving
existence and uniqueness.

Along a segment of profiles off the rim, implicit differentiation gives
\[
 (\id-K)\dot y=2\E_x W_xg_x\dot f_x .
\]
By \eqref{isotrop} the right side has norm at most
$\sqrt2\norm{\dot f}_\infty$. Hence
$\Lip\PP\le\sqrt2/(1-1/\sqrt2)$. Dilation of profiles toward zero
gives the continuous extension, and the identity $\PP G=\id$
holds first in the interior and then everywhere.
\end{proof}

\subsection{The differential on a chart}
Put $y=\PP(f)$ and $A=\dif y$, with oriented orthonormal frames on
both sides, using $\gamma$ on the source. Denote its signed Jacobian
by $J$. At interior values define
\[
 H=2\E_x W_x g_x\otimes\dif f_x,\quad
 Z_x=\dif f_x-H^*g_x,\quad Q=1-\det H .
\]
Here and below we identify covectors and vectors using the stated
metrics. The implicit function theorem applies to
\eqref{moment} locally with $f$ in $L^2(\T)$, since its derivative
in $y$ is invertible. Section~\ref{prelim} therefore gives
$H=(\id-K)A$ almost everywhere. By \eqref{isotrop},
$\E_x W_xg_x\otimes Z_x=0$. With $|\cdot|$ denoting Hilbert--Schmidt
norm on matrices,
\begin{align}
 Q&=\E_x W_x(1-|\dif f_x|^2)+\E_x W_x|Z_x|^2+
                         \tfrac12|H|^2-\det H\ \ge0,\label{qdef}\\
 1-J&=Q-k^2J,\qquad |J|\le (1-k^2)^{-1}\le2 .\label{jac}
\end{align}
Indeed $|H|^2\le2$, and $\det(\id-K)=1-k^2$.
The rim has zero two-dimensional measure. We set $k=0$ on it.
We will use
\begin{equation}\label{energy}
 |AA^*-\id|^2+\E_x W_x\big(|\dif b_x|^2+1-|\dif f_x|^2\big)
                    \le C(Q+k^2).
\end{equation}
To see this, $\dif b_x=Z_x-A^*K^*g_x$ and $A$ is uniformly bounded.
For $\det H\ge0$, the singular values $\sigma_i$ satisfy
$\sum_i(\sigma_i-1)^2\le4(1-\det H)$ by
$\sigma_1+\sigma_2\ge2\sqrt{\det H}\ge2\det H$.
For $\det H<0$ use $Q\ge1$. Now $A-H=KA$ gives the claim.

Two estimates valid at every interior profile will be useful.
Compare $f$ to a nearest round profile and then apply \eqref{third}
to obtain
\begin{equation}\label{point}
 \norm b_\infty\le(1+\Lip\PP)\rho(f),\qquad
 k\le C\lambda^{-1}\rho(f).
\end{equation}

\section{A square identity for the spherical kernel}\label{scalar}

Let $f$ be off the rim. Then $\norm u_\infty<1$ for $u_x=\sin f_x$.
The kernel \eqref{kernel} is nonnegative. Indeed, the uncentered
distances $l_x=\pi/2-f_x$ satisfy, for $s=d_\T(x,y)$,
\[
 |l_x-l_y|\le s\le\min(l_x+l_y,2\pi-l_x-l_y)
\]
by the two Lipschitz inequalities at $y$ and its antipode. Thus
$|\cos s-u_xu_y|\le\sin l_x\sin l_y$, as required.

\subsection{Completing a weighted square}
Let $\mathcal H$ be the circular Hilbert transform with multiplier
$-i\sgn n$ and let $R$ be translation by $\pi$ in this subsection.
Put
\[
 q=\frac1{1+u},\qquad w=\frac1{1-u^2}=qRq=\frac{q+Rq}{2},
 \qquad a=\E w=\E q .
\]
Define the symmetric kernel $L$ and a function $V$ by
\[
 L(x,y)=(u_x-u_y)\cot\frac{x-y}{2},\qquad
 V=\frac{\mathcal Hq}{a q}.
\]
Here $L$ is bounded by Lipschitz continuity and $V\in L^2$.

\begin{lemma}\label{square}
One has the identity
\begin{equation}\label{exact-square}
 2\Delta(f)=\E_{x,y}w_xw_y|L(x,y)-V_x-V_y|^2 .
\end{equation}
\end{lemma}
\begin{proof}
For $L'=L(x,y+\pi)$ and $c=\cos(x-y)$, elementary half-angle
identities give
\[
 \frac{L^2+(L')^2}{2}
  =\frac{2(u_x^2+u_y^2-2c u_xu_y)}{1-c^2}-u_x^2-u_y^2 .
\]
Hence $p_f=(w_x+w_y)/2-w_xw_y(L^2+(L')^2)/4$ and
\begin{equation}\label{Eker}
 \E p_f=a-\tfrac12\E_{x,y} w_xw_y L^2 .
\end{equation}
The principal value formula for $\mathcal H$ gives
\[
 \E_y w_y L(x,y)=u\mathcal Hw-\mathcal H(uw)
       =\tfrac12\left(\frac{\mathcal Hq}{q}
                 -\frac{\mathcal H(Rq)}{Rq}\right)
       =\tfrac a2(V-RV).
\]
For clarity, this formula follows by using conjugate Poisson kernels
$2s\sin t/(1-2s\cos t+s^2)$ and letting $s\uparrow1$. The multiplier
converges boundedly and the factor $u_x-u_y$ cancels the singularity.
Since $R$ commutes with $\mathcal H$ and is self-adjoint,
\[
 \E wV=a^{-1}\E (Rq)\mathcal Hq=0,\qquad
 \E wV(RV)=a^{-2}\E(\mathcal Hq)\mathcal H(Rq)
           =a^{-2}(a-a^2).
\]
The latter equality uses $\mathcal H^*\mathcal H$ equal to projection
off the constants. In the expansion of the square the terms other than
$\E w_xw_y L^2$ sum to
\[
 -4\E_{x,y}w_xw_yL V_x+2a\E wV^2+2(\E wV)^2
       =2a\E wV(RV)=2(1-a).
\]
Now apply \eqref{Eker}.
\end{proof}

\subsection{The sharp constant}
Write $E(x,y)=L(x,y)-V_x-V_y$. At $x=y+t$, the Fourier coefficient
of $L$ in $y$ at $n>0$ is $\widehat u(n)$ times
\[
 (e^{int}-1)\cot(t/2)
       =i\left(1+e^{int}+2\sum_{j=1}^{n-1}e^{ijt}\right).
\]
Use conjugation for $n<0$. The two extreme frequencies in $t$ give
$-(\mathcal Hu)_x-(\mathcal Hu)_y$. Each remaining term has nonzero
frequency in both $x$ and $y$, so is orthogonal to all sums of
one-variable functions. Parseval yields
\begin{align}
 2\Delta(f)
  ={}&4\sum_{|n|\ge2}(|n|-1)|\widehat u(n)|^2
        +2\norm{V+\mathcal Hu}_2^2+2|\E V|^2 \notag\\
   &+\E_{x,y}(w_xw_y-1)|E(x,y)|^2 .\label{parseval}
\end{align}
This proves \eqref{rem}. If $\Delta=0$, oddness under a half-turn
leaves only $u_x=A\cos x+B\sin x$ with $A^2+B^2<1$. Conversely,
for this harmonic the kernel is $W_xW_y$ at the corresponding round
point, so its mean is one.

Even equality in \eqref{rem} forces this conclusion. If $u\ne0$,
choose distinct $x_1,x_2$ in $\{w>1\}$ with $E(x_i,y)=0$ for
almost every $y$, using \eqref{parseval}. Subtract these identities
and multiply by
$\sin((x_1-y)/2)\sin((x_2-y)/2)$. The coefficient of $u_y$ is a
nonzero constant, up to sign $\sin((x_1-x_2)/2)$. All other terms
belong to the span of $1,\cos y,\sin y$. Continuity and the half-turn
condition give the assertion.

For sharpness take $u_x=\tau\cos(nx)$ with odd $n\ge3$ fixed and
$0<|\tau|<1/n$. Then $|(\arcsin u)'|\le n|\tau|$.
As $\tau\to0$ one has $w=1+O(\tau^2)$ uniformly,
$V=-\mathcal Hu+O(\tau^2)$ in $L^2$ and $L=O_n(\tau)$ uniformly.
Thus \eqref{parseval} gives
$\Delta=(n-1)\tau^2+O_n(\tau^4)$, as desired.

\subsection{The weights near the rim}
The unweighted Fourier estimate alone loses information when the
projected point is near the equator. In this regime the change of
angle in \eqref{isotrop} compensates for both singular factors in
\eqref{exact-square}.

\begin{lemma}\label{weighted}
For $y_0=\PP(f)$ of height $\lambda>0$ and $b=f-G(y_0)$ one has
\[
 \E_X |b_x|^2\le C\lambda^2\Delta(f),\qquad k^2\le C\Delta(f),
\]
with an absolute constant.
\end{lemma}

\begin{proof}
Rotate longitude so $G_x(y_0)=\arcsin(t\cos x)$, and use $d_x,W_x,X$
as in Section~\ref{proj}. We first show $\norm b_\infty\le C\lambda$.
It suffices to take $t\ge1/2$. For $z=\cos X$,
$G_x(y_0)=\arctan(tz/\lambda)$. The radial component of the moment
equation gives
\[
 \E_X |z|(\pi/2-\sgn(z) f_x)
 =\E_X |z|\arctan\frac{\lambda}{t|z|}
 \le2\lambda .
\]
On $|X|\le\pi/4$ one has $|x|\le\lambda$ by
$\tan x=\lambda\tan X$, and $z\ge1/\sqrt2$.
The integrand is nonnegative. Hence $\pi/2-f_0\le C\lambda$ by
the angular Lipschitz bound. Apply \eqref{rimdistance} to $f$ and
$G(y_0)$, using $\pi/2-G_0(y_0)=\arcsin\lambda$.
In particular
\[
  \cos f_x\le d_x+C\lambda\le C'd_x,\qquad
  w_x\dd x\ge c_0\lambda^{-1}\dd X
\]
for an absolute $c_0>0$.

Take the half-difference of $E(x,y)$ at $y$ and $y+\pi$. This is
an orthogonal projection for the measure with density $w_xw_y$.
The result is
\[
 D(x,y)=\frac{u_x-\cos(x-y)u_y}{\sin(x-y)}
                -\frac{V_y-V_{y+\pi}}2.
\]
With $Y$ the gradient angle corresponding to $y$, we obtain
$\E_{X,Y}|D|^2\le C\lambda^2\Delta(f)$. By the determinant of the
angular transformation,
\[
 \sin(X-Y)=\frac{\lambda\sin(x-y)}{d_xd_y}.
\]
Both $\cos x/d_x$ and $\sin x/d_x$ are first harmonics of $X$.
Since $\E_X b_xe^{iX}=0$, it follows that
\begin{align*}
 \E_X b_x \sin(X-Y)D(x,y)
 &=\frac{\lambda}{d_y}\E_X b_x\frac{u_x-t\cos x}{d_x}\\
 &\ge\frac{\lambda}{2d_y}\E_X b_x^2 .
\end{align*}
Indeed the mean of the cosine between $G_x(y_0)$ and $f_x$
is at least $d_x/2$ by concavity on $[-\pi/2,\pi/2]$. Apply
Cauchy--Schwarz in $X$, square and average in $Y$. Since
$\lambda^2/d_y^2=\cos^2 Y+\lambda^2\sin^2Y$ has mean at least
$1/2$, this gives the first bound. The second follows from
\eqref{third}.
\end{proof}

\subsection{Area inequalities}
Let $U$ be any real rectifiable current in $\X$ with
$\partial U=\partial S_R$. By Section~\ref{prelim},
$\PP\push U=\br{C_R}$. Thus \eqref{jac} gives
\begin{equation}\label{realineq}
 A_R=\int_{\{\PP(f)\in C_R\}} J\dd m
 \le\M(U)+2\int_{\{\PP(f)\in C_R\}} k(f)^2\dd\mu_U(f).
\end{equation}
For $R=\pi/2$, Lemma~\ref{weighted} proves \eqref{universal} and
completes Theorem~\ref{kernelthm}. For $R<\pi/2$, \eqref{point}
gives
\begin{equation}\label{capreal}
 A_R-\M(U)\le C(\cos R)^{-2}\D(U).
\end{equation}
If \eqref{collar} holds, take $R=\pi/2-r$ and
$U=T-(S-S_R)$. The subtracted current is exactly $T\res N_r$,
since a parallel has zero two-area. Hence
\begin{equation}\label{strip}
  \M(T)-2\pi=\M(U)-A_R,\qquad
  \D(T)=\D(U),\qquad T-S=U-S_R .
\end{equation}
This proves \eqref{negative} and its consequence for $h$, since one
need only consider $\M(T)\le2\pi$.

\begin{corollary}\label{generalambient}
Let $S'$ be an isometric copy of the hemisphere current in a metric
space and let $T'$ be a compactly supported real rectifiable filling
of $\partial S'$. Write $h=\sup_{\spt T'}\dist(\cdot,\spt S')$.
If the two currents agree on the collar in $\spt S'$ of width
$0\le r<\pi/2$, then
\[
             \M(T')\ge2\pi-C\min\{h,h^2/\sin r\}.
\]
At $r=0$ only the first bound is intended.
\end{corollary}
\begin{proof}
Extend the identification with $G(\HH)$ to a nonexpanding map as in
Section~\ref{prelim}. Remove the collar from $T'$ before mapping, and
call the pushforward $U$. It has boundary $\partial S_R$,
$R=\pi/2-r$, and $\rho\le h$ on its support. Its mass is at most
$\M(T')-(2\pi-A_R)$. By \eqref{jac} and \eqref{point}, the positive
Jacobian of $\PP$ is at most $1+C h^2/\lambda^2$. Integrate the
reciprocal of this bound against $\PP\push U=\br{C_R}$, using
$\lambda$ as height. It follows that
\[
 2\pi-\M(T')\le A_R-\M(U)
 \le 2\pi\int_{\sin r}^1\frac{Ch^2}{\lambda^2+Ch^2}\dd\lambda .
\]
The integral is $O(h)$ by rescaling and $O(h^2/\sin r)$ for
positive $r$ by comparison with $\lambda^{-2}$.
\end{proof}

\section{Integer multiplicity and signed sums}\label{int}

We prove a cap theorem in the full hull. Points over the complement
of the cap will be included among the exceptional points, regardless
of how close their profiles are to the rim.

\begin{theorem}\label{cap}
Let $0<R<\pi/2$. There exist $c,\delta>0$ depending only on $R$
such that if $U$ is integral in $\X$, $\partial U=\partial S_R$ and
$\min\{\F(U-S_R),\D(U)\}<\delta$, then
\[
 \M(U)-A_R\ge c\big(\D(U)+\F(U-S_R)^2\big).
\]
\end{theorem}

In this section and the next all implicit constants may depend on $R$.
Use the oriented chart copies of Section~\ref{prelim} for $U$. Write
$y=\PP(f)$ on their union $\Omega$. The matrices $A,H,K$ and the
scalars $J,Q,k$ are those of Section~\ref{proj}.

\subsection{Counting}
Since $\PP\push U=\br{C_R}$, the signed number of preimages over
almost every $y$ is one inside $C_R$ and zero outside. Here the
preimages are regular points on the chart copies. Their number is
finite almost everywhere by $\int |J|\dd m\le2\M(U)$.
The nondifferentiability and critical sets in the charts have
images of area zero. One can partition the full-rank sets, up to
null sets, into countably many Borel pieces on which the projection
is injective, by the bi-Lipschitz decomposition of Lipschitz maps
\cite{Kir}. This gives measurable inverse branches for all the sums
below.

Let $D\subset C_R$ consist of points with exactly one regular
preimage and $J\ge1/2$ there. Denote the corresponding part of
$\Omega$ by $B$ and put $E=\Omega\setminus B$. The planar area
formula in round coordinates gives
\begin{equation}\label{badcost}
                 \int_E(1-J)\dd m\ge\tfrac13 m(E).
\end{equation}
In fact the density of projected regular area relative to round area
is $\sum 1/|J|$. Over a point of the cap with more than one regular
preimage, the signed count requires at least three. Thus the density
is at least $3/2$ by \eqref{jac}. Subtracting one leaves at least
one third of that density. With just one preimage and $J<1/2$
the density exceeds two. Outside the cap the signed count vanishes,
and on the critical set the integrand is one. This proves
\eqref{badcost}, which is an estimate on whole fibers.

Define the nonnegative quantity $\ell$ and the corrected excess $e$
by
\begin{align}
 \ell&=\int_B k^2J\dd m,\qquad e=\M(U)-A_R+2\ell ,\notag\\
 e&=\ell+\int_B Q\dd m+\int_E(1-J)\dd m
       \ \ge\ \ell+\int_B Q\dd m+\tfrac13 m(E).
                                      \label{corrected}
\end{align}
Here we used \eqref{jac} on $B$. In particular
$\int_B (Q+k^2)\dd m\le3e$. The goal is to prove
\begin{equation}\label{goals}
             \ell\le C e^{5/4},\qquad \D(U)\le C e
                        \qquad(0<e\le1/2).
\end{equation}
The first estimate makes the subtraction of $2\ell$ harmless
at small excess. The second measures the deviation in the uniform
norm on profiles.

\subsection{Differentiating a signed sum}
Set $R_1=(R+\pi/2)/2$. Use the Lipschitz coordinates
\[
      z(y)=\frac{(y_1,y_2)}{\max\{y_3,\cos R_1\}} .
\]
On $C_{R_1}$ these are gnomonic coordinates and the cap $C_R$ is the
disk of radius $\tan R$. We use the same notation $D$ for its good
subset in these coordinates and write $z$ also for $z\circ\PP$.
Choose a smooth cutoff $\chi$ on $\HH$, equal to one near $C_R$
and supported in the interior of $C_{R_1}$. The radial coordinate
$|z|$ increases strictly up to the rim, so no exterior point has an
image in the good disk. The cutoff vanishes near the parallel where
the coordinate formula changes. For each angle $x$ put
$q_x(f)=\chi(\PP(f)) b_x(f)$. This function is uniformly Lipschitz
and vanishes on $\spt\partial U$. Denote by $U_x(z)$ the signed sum
of $q_x$ over regular preimages of $z$, counted with the signs of the
coordinate Jacobian. Only the gnomonic part contributes. We can take
the same inverse branches for every $x$.

For a compactly supported smooth one-form $\omega$ on the plane,
the boundary identity on the full current gives
\begin{equation}\label{stokes}
 \int_{\R^2}U_x\,\dif\omega
       =U(q_x z^*\dif\omega)=-U(\dif q_x\wedge z^*\omega).
\end{equation}
To verify this, write
$\omega=\sum_i l_i\dd z_i$ and apply $\partial U$ to the pairs
$(q_x(l_i\circ z),z_i)$. There are no boundary assertions about
individual chart domains.

On $D$ put $T_x=\dif b_x A^{-1}$ as a covector on the sphere, written
in the $z$ coordinates, and extend it by zero. It is uniformly bounded
since $J\ge1/2$ and $|A|$ is bounded. Changing variables on $B$ in
\eqref{stokes}, and bounding the integral over $E$ by the Lipschitz
constants, gives the distributional formula
\begin{equation}\label{BV}
 D_zU_x=T_x\dd z+\sigma_x,\qquad
 |\sigma_x|\le C\Lambda,\qquad
 \Lambda=z\push(\ind_E\dd m),\qquad \norm\Lambda\le3e .
\end{equation}
Here $\dif z$ in a measure denotes Lebesgue measure on the plane,
and $\norm\Lambda$ denotes total variation on the entire plane.
The same positive measure controls the errors in every direction.
It includes the possible contribution of rank-one differentials
in \eqref{stokes}. The area formula also gives
\begin{equation}\label{point-BV}
 |U_x|\dd z\le C(\ind_D\dd z+\Lambda).
\end{equation}
More explicitly, testing with
$\omega=\phi_1\dd z_2-\phi_2\dd z_1$ gives the two components of
$\sigma_x$ by pushing forward on $E$ the signed densities of
$\dif q_x\wedge\dif z_2$ and $-\dif q_x\wedge\dif z_1$.
They are jointly measurable in the chart point and $x$ by
Section~\ref{prelim}. Total variation on the common support disk
can be computed with a countable dense set of continuous tests.

\subsection{The directional equations}
For $v=(\cos x,\sin x)$ write
\[
 d=1+|z|^2,\qquad c=c(z,v)=(1+\det(z,v)^2)^{1/2},\qquad Z_v=cU_x .
\]
On the gnomonic chart, the metric in matrix form is
$d^{-1}\id-d^{-2}zz^{\mathsf T}$. Differentiating
$G_x=\arcsin((z\cdot v)/\sqrt d)$ gives
\begin{equation}\label{gnomonic}
 g_x=(d/c)v,\qquad W_x=\sqrt d/c^2,\qquad \partial_v c=0 .
\end{equation}
The first formula gives contravariant components. The moment equation
on each branch implies, on taking signed sums,
\begin{equation}\label{moment-Z}
 \E_v H_0(z,v)Z_v(z)=0,\qquad
 H_0=\big(\E_v c^{-4}vv^{\mathsf T}\big)^{-1}c^{-4}v,\qquad
 \E_v H_0 v^{\mathsf T}=\id .
\end{equation}
Indeed the cutoff is independent of $v$ and the matrix being inverted
is positive definite. All the functions $Z_v$ are supported in a
fixed disk, and $H_0$ is smooth on every bounded disk. By
\eqref{BV}--\eqref{point-BV},
\begin{equation}\label{bvZ}
 |Z_v|\le C\ \text{on }D,\qquad
 |Z_v|\dd z+|D_z Z_v|\le C(\ind_D\dd z+\Lambda).
\end{equation}

On $D$ introduce the symmetric form and tensor
\[
 L(w,w)=\tfrac12\big(|A^{-1}w|_\gamma^2-|w|_{\HH}^2\big),
      \qquad F=d L ,
\]
using covariant components in the plane and zero extension.
By \eqref{energy}, \eqref{corrected} and the bounded inverse on $B$,
$\norm F_2^2\le Ce$. The important sign comes from
\begin{align}
 l_v&=L(g_x,g_x)-T_x(g_x) \notag\\
 &=\tfrac12\big(|A^{-1}g_x-(\dif f_x)^\sharp|_\gamma^2
                          +1-|\dif f_x|_\gamma^2\big)\ge0 .
                                                   \label{sign}
\end{align}
Indeed $\dif b_x=\dif f_x-A^*g_x$. Extend $l_v$ by zero. The vector
in the square is bounded in norm by
$C|AA^*-\id|+|\dif b_x|$. The angular weight $W_x$ is bounded below
on $C_R$, so \eqref{energy} and change of variables give
$\int\E_v l_v\dd z\le Ce$.

Equations \eqref{BV} and \eqref{gnomonic} now give
\begin{equation}\label{transporteq}
 \partial_v Z_v=F(v,v)\dd z-\nu_v,\qquad
 \nu_v=(c^2/d)l_v\dd z-c\,v\cdot\sigma_x,\qquad
 \nu_v^-\le C\Lambda .
\end{equation}
Although the first estimate on $l_v$ is averaged, one has
$\norm{\nu_v}\le Ce$ for almost every $v$. In fact
$\E_v\norm{\nu_v}\le Ce$, while the signed total mass of $\nu_v$
is $(\int F\dd z)(v,v)$ by compact support. On quadratic forms the
mean absolute value on the unit circle controls the maximum. This
bounds the signed mass uniformly, and the last inequality of
\eqref{transporteq} bounds its negative part.

In the Fourier convention with kernel $e^{-iz\cdot\xi}$ we conclude
\begin{equation}\label{transverse}
 |\widehat F(\xi)(n,n)|\le Ce
                \qquad(|n|=1,\quad \xi\cdot n=0).
\end{equation}
Indeed take $v=n$ in the transformed equation. This works for
almost every direction and all its transverse frequencies, and
then for all such pairs by continuity of $\widehat F$.

\section{Estimating the error on single sheets}\label{transport}

We now derive \eqref{goals}. The transverse Fourier coefficient of
$F$ is small by \eqref{transverse}, while the other two coefficients
need only be bounded in $L^2$. We remove the latter by a vector
potential. The moment condition will recover the potential from the
same estimates that bound the remaining error.

\subsection{Removing a symmetric gradient}
For $\xi\ne0$ write $p=\xi/|\xi|$, $n=p^\perp$ and put
\begin{align*}
 \widehat F^\perp(\xi)&=\widehat F(\xi)(n,n)n\otimes n,\\
 \widehat\beta(\xi)&=\frac{\widehat F(\xi)(p,p)p+
                            2\widehat F(\xi)(p,n)n}{i|\xi|}.
\end{align*}
Thus $F=\operatorname{sym}\nabla\beta+F^\perp$ in distributions,
where $\operatorname{sym}$ is the average with the transpose.
The multipliers are locally integrable at zero in dimension two,
and $\norm{\widehat F^\perp}_\infty\le Ce$. We also have
\begin{equation}\label{beta}
 |\beta(z)|\le C\sqrt e/\dist(z,\spt F)\qquad (z\notin\spt F).
\end{equation}
Indeed $\norm F_1\le C\sqrt e$ by bounded support. The degree
$-1$ symbol taking $F$ to $\beta$ has kernel bounded by $C/|z|$.
To check this, split the symbol by a smooth dyadic partition on
annuli. The kernels are bounded by
$C_N2^j(1+2^j|z|)^{-N}$ by dilation and integration by parts.
Their sum is bounded by $C/|z|$ for $N>1$, with convergence also
in distributions by local integrability and decay against test
functions. This proves \eqref{beta}.

Let $\eta$ be a smooth nonnegative function of integral one supported
in the unit disk. Use a subscript $a$ for convolution with
$\eta_a(z)=a^{-2}\eta(z/a)$, $0<a\le1$. Set
$Y_{v,a}=Z_{v,a}-\beta_a\cdot v$. By \eqref{transporteq},
\[
      \partial_v Y_{v,a}\le F^\perp_a(v,v)+C\Lambda_a .
\]
Fix a disk $D_0$ containing the supports of $F,\Lambda,Z_v$, with a
margin of two. For $z\in D_0$ and $L\ge L_0$ sufficiently large,
$Z_{v,a}(z\pm Lv)=0$ and $|\beta_a(z\pm Lv)|\le C\sqrt e/L$.
Integrating from $z-Lv$ to $z$ bounds $Y_{v,a}$ above. Integrating
from $z$ to $z+Lv$ bounds it below. Thus
\begin{equation}\label{lineest}
 |Y_{v,a}(z)|\le\frac{C\sqrt e}{L}+
 \sum_{\pm}\left|\int_0^L
  \big(F^\perp_a(v,v)+C\Lambda_a\big)(z\pm tv)\dd t\right|.
\end{equation}
The absolute value is taken after integration. In particular the
signed tensor term retains its Fourier cancellation.

\subsection{An estimate on segments}
For a distribution $f_0$ with $\norm{\widehat f_0}_\infty\le Ce$
consider $I(z,v)=\int_0^L (f_0)_a(z+tv)\dd t$.
For $v=(\cos x,\sin x)$ the multiplier
$m_L(\xi,v)=\int_0^L e^{it\xi\cdot v}\dd t$ satisfies
\[
  \E_v|m_L|^2\le CL/|\xi|,\qquad
  \E_v|\partial_x m_L|^2\le CL^3|\xi|.
\]
For the first inequality integrate
$C\min(L^2,|\xi\cdot v|^{-2})$ on the unit circle. For the second
use $|\partial_x m_L|\le C|\xi| L\min(L,|\xi\cdot v|^{-1})$,
by one integration by parts. Plancherel and polar integration, using
rapid decay of $\widehat\eta(a\xi)$, yield
\[
 \norm I_{L^2_{z,v}}^2\le Ce^2 L/a,\qquad
 \norm{\partial_x I}_{L^2_{z,v}}^2\le Ce^2 L^3/a^3 .
\]
For fixed $L=L_0$ the elementary circle inequality
$\norm u_\infty^2\le C\norm u_2(\norm u_2+\norm{u'}_2)$
and Cauchy--Schwarz in $z$ give
$\int\sup_v |I|^2\dd z\le Ce^2/a^2$.
Apply these bounds to $\Lambda$ and each entry of $F^\perp$ in
\eqref{lineest}. We obtain
\begin{align}
 \int_{D_0}\E_v|Y_{v,a}|^2\dd z
        &\le C(e/L^2+e^2L/a), \label{lineL2}\\
 \int_{D_0}\operatorname*{ess\,sup}_v|Y_{v,a}|^2\dd z
        &\le C(e+e^2/a^2). \label{lineSup}
\end{align}
The first estimate holds for every $L\ge L_0$. In the second we
used the fixed length. These arguments apply on a common full set of
directions since the distribution identities can be tested on a
countable dense family before convolution.

\subsection{Recovering the potential}
Commuting convolution past $H_0$ in \eqref{moment-Z} and using
\eqref{bvZ} gives
\[
 |\E_v H_0(z,v)Z_{v,a}(z)|\le Ca(1+\Lambda_a(z))
                           \quad(z\in D_0).
\]
Its $L^2(D_0)$ norm is at most $C(a+e)$, since
$\norm{\eta_a}_2=C/a$. By the normalization of $H_0$,
\[
       \beta_a=\E_v H_0 Z_{v,a}-\E_v H_0 Y_{v,a}.
\]
Thus \eqref{lineL2} and \eqref{lineSup} also hold with $Z_{v,a}$
in place of $Y_{v,a}$, upon adding $C(a^2+e^2)$ on the right.

For a compactly supported scalar function $u$ of bounded variation,
\begin{equation}\label{potential}
 |u-u_a|\le C K_a*|Du|\quad\text{a.e.},\qquad
 K_a(z)=\ind_{\{|z|\le a\}}/|z| .
\end{equation}
For smooth $u$, integrate the derivative along the segment from $z$
to $z-w$ in the convolution. Changing variables $w\mapsto tw$
bounds the resulting kernel at $w$ by
$C|w|a^{-2}\int_{|w|/a}^1 t^{-3}\dd t\le C/|w|$ for $|w|\le a$.
For general $u$ apply this to a second mollification. The right
side is dominated by the corresponding mollification of
$C K_a*|Du|$, so passage to Lebesgue points proves \eqref{potential}.

By \eqref{bvZ}, $|Z_v-Z_{v,a}|\le C(a+K_a*\Lambda)$ almost
everywhere in $(z,v)$. The last convolution has $L^1$ norm at most
$Cae$. On $D$ we can use the bound $|Z_v|\le C$ when
$K_a*\Lambda>1$ and square the estimate otherwise. Thus on $D$
\[
        |Z_v|^2\le C\big(|Z_{v,a}|^2+a^2+K_a*\Lambda\big).
\]
Taking $L=L_0 e^{-1/8}$, $a=e^{5/8}$ in the first estimate and
$L=L_0$, $a=\sqrt e$ in the second proves
\begin{equation}\label{both}
 \int_D\E_v|Z_v|^2\dd z\le Ce^{5/4},\qquad
 \int_D\operatorname*{ess\,sup}_v |Z_v|^2\dd z\le Ce .
\end{equation}
Indeed the respective bounds before substitution are
$C(e/L^2+e^2L/a+a^2+e^2+ae)$ and
$C(e+e^2/a^2+a^2+e^2+ae)$.

On $D$ we have $Z_v=c b_x$ on the unique positive sheet. By
angular continuity the essential supremum there is the supremum.
Formula \eqref{third} with bounded coefficients on the cap and the
first estimate of \eqref{both} bound $\ell$ by $Ce^{5/4}$. On $B$
use $\rho(f)\le\norm b_\infty$ and $J\ge1/2$ to apply the second
estimate. The rest contributes at most $\pi^2m(E)$ to $\D(U)$.
This proves \eqref{goals}.

\subsection{Closing the comparison}
We record two consequences of the projection that relate our
different measures of closeness.

\begin{lemma}\label{flatlemma}
For any $0<R\le\pi/2$ and any real rectifiable $U$ with
$\partial U=\partial S_R$,
\[
        \F(U-S_R)\le C\int\rho\dd\mu_U
                    \le C\big(\M(U)\D(U)\big)^{1/2}.
\]
If $R<\pi/2$, $\F(U_j-S_R)\to0$ and $\limsup_j \M(U_j)\le A_R$,
then $\D(U_j)\to0$.
\end{lemma}
\begin{proof}
The straight homotopy from $f$ to $G(\PP(f))$ lies in the convex
space $\X$. It is uniformly Lipschitz in $f$ and has speed at most
$C\rho(f)$ by \eqref{point}. The image of the interval product with
$U$ has boundary $S_R-U$, since the homotopy fixes the prescribed
boundary and $\PP\push U=\br{C_R}$. In the interval product formula
\cite[Definition 2.6 and Theorem 2.7]{Wen} each term in a test of this image differentiates
one coordinate in time and two on $U$. Thus its mass is at most
$C\int\rho\dd\mu_U$. Cauchy--Schwarz gives the second inequality.

For the last claim choose a Lipschitz cutoff $0\le\zeta\le1$ equal
to one on $G(C_R)$ and zero at distance at least $s$ from it. For
small $s$, $\PP$ maps its support into a fixed proper cap, so
$k\le Cs$ there. In stereographic coordinates $p=(p_1,p_2)$ of
$\PP$ the expression $\int\zeta J\dd m$ is the test of the current
against $(4\zeta/(1+|p|^2)^2,p_1,p_2)$. By \eqref{flat-test} its
value on $U_j$ converges to $A_R$. Since $J\le1+Cs^2$ there,
\[
 \liminf_j\int\zeta\dd\mu_{U_j}\ge A_R/(1+Cs^2).
\]
Use $\rho\le s$ on the support and $\rho\le\pi$ everywhere else.
The mass bound gives $\limsup_j\D(U_j)\le C's^2$. Let $s\downarrow0$.
\end{proof}

\begin{proof}[Proof of Theorems \ref{cap} and \ref{A}]
For sufficiently small $e>0$, \eqref{goals} gives
$\M(U)-A_R=e-2\ell\ge e/2\ge c\D(U)$. The mass is then bounded,
so Lemma~\ref{flatlemma} gives the same bound with $\F(U-S_R)^2$.
If $e=0$, then $\ell=0$, $m(E)=0$ and $Q=k=0$ almost everywhere
on $B$. Hence $\dif b_x=0$ by \eqref{energy}. Equation \eqref{BV}
gives $D_z U_x=0$ for almost every $x$. By compact support
$U_x=0$, so the single-sheet property and angular continuity give
$b=0$ almost everywhere. Consequently $U=G\push\PP\push U=S_R$.

For completeness, if the theorem failed we could take a sequence
$U_j$ with $\min\{\F_j,\D_j\}<1/j$ and
\[
 \M(U_j)-A_R<j^{-1}(\D_j+\F_j^2),
 \qquad \F_j=\F(U_j-S_R),\quad \D_j=\D(U_j).
\]
Pass to a subsequence on which one term of the minimum tends to zero.
If $\D_j\to0$ use $\F_j^2\le C\M(U_j)\D_j$.
If $\F_j\to0$ use $\D_j\le\pi^2\M(U_j)$.
In both cases $\limsup_j\M(U_j)\le A_R$, and Lemma~\ref{flatlemma}
gives $\D_j\to0$ in the second case. Since $\ell\le C_R\D(U)$ by
\eqref{point} on $B$, \eqref{corrected} now gives $e_j\to0$.
This contradicts the small-excess result. Finally \eqref{strip}
proves Theorem~\ref{A}.
\end{proof}

\subsection{A criterion in terms of intrinsic distances}
Here is a consequence in which the closeness assumption uses only
distances from the surface to its own boundary.

\begin{corollary}\label{intrinsic}
Let $0<R<\pi/2$ and let $M$ be a compact connected oriented
Riemannian surface with an orientation-preserving diffeomorphism
$\gamma\colon\partial C_R\to\partial M$. Suppose
$d_M(\gamma v,\gamma w)\ge d_{C_R}(v,w)$ for all boundary points.
Set
\[
 E(p)=\min_{y\in C_R}\ \max_{w\in\partial C_R}
              \big(d_M(p,\gamma w)-d_{C_R}(y,w)\big)_+ ,
 \qquad a_+=\max(a,0).
\]
If $\int_M E^2\dd A$ is sufficiently small in terms of $R$,
then $\area(M)\ge A_R$. Equality holds only for an isometry
$C_R\to M$ extending $\gamma$.
\end{corollary}
\begin{proof}
Extend the prescribed boundary profiles to a nonexpanding
$F\colon M\to\X$. Fix $p$, a minimizing $y$ and an anchor $x$.
If $y$ is interior, the great semicircle from $e_x$ to $-e_x$
through $y$ cuts the convex cap in an interval. At its two endpoints
$w$ the differences $G_x(w)-G_x(y)$ are the two signed distances
$\pm d_{C_R}(y,w)$, one of each sign. The two Lipschitz inequalities
for $F$ give $|F(p)_x-G_x(y)|\le E(p)$. If $y$ is on the boundary
use $w=y$. Thus $U=F\push\br M$ has $\D(U)\le\int_M E^2\dd A$
and $\M(U)\le\area(M)$. Apply Theorem~\ref{cap}.

In equality $U=S_R$. The measure inequality $\mu_U\le F\push\dif A$
is equality by total masses. As $M$ is compact and area has full
support, $F(M)=G(C_R)$. Thus $G^{-1}F$ is a nonexpanding map onto
$C_R$ taking $\br M$ to $\br{C_R}$ and boundary to boundary, with
equal area. The volume rigidity theorem of Z\"ust
\cite[Theorem 1.2]{ZuRig} gives the asserted isometry. Its target
hypotheses hold since the cap is the completion of its geodesically
convex Riemannian interior, and inscribed Riemannian volume is
Euclidean rigid in the sense of \cite[\S 2]{ZuRig}.
\end{proof}

Likewise, in Corollary~\ref{generalambient}, for integral $T'$,
$r>0$ and sufficiently small $h$ depending on $r$, we have
$\M(T')\ge2\pi$, with equality only up to an isometry fixing the
prescribed boundary. Indeed we may assume $\M(T')\le2\pi$.
The current $U$ obtained there after removing the collar and mapping
to $\X$ satisfies $\D(U)\le2\pi h^2$. Apply Theorem~\ref{cap}.
In equality the full pushforward is $S$. The support and rigidity
argument just given applies to the full current with target $\HH$.

\section{A perturbation with permuted sheets}\label{ansatz}

We turn to the upper bound in Theorem~\ref{B}. The construction
has two features. The first is a family of sheets on which a single
metric makes \emph{all} the anchor differentials unit covectors
through order two. The second is a choice of angular periods for
which the saving on these sheets exceeds the area of the pieces
joining them. We give the local calculation first.

\subsection{Coordinates on a sheet}
Use stereographic coordinates $a=\varrho e^{i\theta}$ on the unit
disk, with $s=|a|^2$, $D=1+s$ and $h=1-s$. The round metric is
$4|\dif a|^2/D^2$. In the rest of the proof $D$ and $h$ are these
radial functions. For an anchor $\psi$ put
$\zeta=e^{-i\psi}$ and $w=\zeta^2$. Our maps to $\X$ have the form
\begin{equation}\label{sheet}
  \Phi(F)_\psi=\arcsin\frac{2\Real(\zeta F)}{1+|F|^2},
 \qquad
 F=a+\eps B w+\eps^2(Y_1w+Y_2w^2).
\end{equation}
For $F=a$ this is $G$ in disk coordinates. Dependence of $F$ on
$w$ ensures the required half-turn symmetry. All changes will be
made on a fixed compact subdisk. On it we will have
$|F-a|+|\partial_\psi F|=O(\eps)$. When $F$ is held fixed,
the absolute angular derivative is bounded by
$2|F|/(1+|F|^2)$, uniformly below one on any compact subdisk.
The additional contribution is at most
$2|\partial_\psi F|$ by the round metric. Thus for small $\eps$
these are indeed profiles in $\X$ and are within $O(\eps)$ of the
corresponding round profiles.

On a region of constant angular speed $\nu$ set
\begin{equation}\label{Bchoice}
 \beta=\beta_0+\nu\theta,\quad
 B=D\sqrt{P(s)}\,e^{i\beta},\qquad
 P'=-kP,\quad k=\frac{2-\nu D/s}{h},\quad \chi=k\bar a .
\end{equation}
Here $P>0$, and $k$ is a radial coefficient unrelated to the matrix
norm in Section~\ref{proj}. We take $\nu=0$ near the origin and
interpret $\nu/s$ there as zero. In Wirtinger derivatives, taken with
$\beta_0$ fixed, the two identities that determine this amplitude are
\begin{equation}\label{Bder}
 D B_a=(2\bar a-\chi)B,\qquad D B_{\bar a}=-a^2\chi B.
\end{equation}
They follow by differentiating $\log(D\sqrt P)$ and using the phase
contributions $\nu/(2a)$ and $-\nu/(2\bar a)$.

A metric is specified by declaring a positively oriented frame
$e_1,e_2$ orthonormal. Use complex components
\[
 u=(e_1-i e_2)a,\qquad v=(e_1+i e_2)a.
\]
Conversely $e_1a=(u+v)/2$ and $e_2a=(v-u)/(2i)$.
The area density in the $a$ plane is $4/(|u|^2-|v|^2)$ when
$|u|>|v|$. This inequality will hold uniformly for small $\eps$,
since the frame below is a bounded perturbation of $(u,v)=(D,0)$. For any $F$ in \eqref{sheet} put
\[
 U=u F_a+\bar v F_{\bar a},\qquad V=v F_a+\bar u F_{\bar a},
 \qquad R=1-wF^2 .
\]
One then has
\begin{equation}\label{unitnorm}
 |\dif\Phi(F)_\psi|=
 \frac{|U+\bar w(R/\bar R)\overline V|}{1+|F|^2}.
\end{equation}
Indeed for $H=\log|(1+\zeta F)/(1-\zeta F)|$ one has
$\sin\Phi(F)_\psi=\tanh H$ and
$\cosh H=(1+|F|^2)/|R|$. Apply $e_1-i e_2$ to $H$ to get
$\zeta U/R+\overline{\zeta V/R}$, which proves \eqref{unitnorm}.

\subsection{The second-order equations}
For $j=1,2$ use the coefficients
\begin{align*}
 l_1&=\overline{\chi B}(a^2 B_a+B_{\bar a}-2aB),&
 d_1&=\chi B(B_a+\bar a^2 B_{\bar a}),\\
 l_2&=-(\bar a-\chi)^2 B^2/D,& d_2&=2a\chi B^2,\\
 A_j&=D(Y_j)_a-2\bar aY_j+l_j,& T_j&=D(Y_j)_{\bar a}+d_j .
\end{align*}

\begin{lemma}\label{jet}
Suppose
\begin{equation}\label{eq2}
 T_2=a^2 A_2,\qquad T_1=a^2 A_1-(1-s^2)A_2 .
\end{equation}
Put $v_2=-A_1-\bar a^2 A_2$, $u_2=\bar a^2 v_2$, and choose
\begin{equation}\label{chooseframe}
 \begin{split}
 u&=D+\eps a^2\overline{\chi B}
        +\eps^2\big((1+2sk-sk^2)DP+u_2\big),\\
 v&=\eps\chi B+\eps^2 v_2 .
 \end{split}
\end{equation}
Then $|\dif\Phi(F)_\psi|=1+O(\eps^3)$ for every anchor.
The error is uniform on a fixed compact subdisk if $B,Y_j$, their
first sheet derivatives and $\chi B$ are uniformly bounded and the
coefficients in \eqref{chooseframe} are uniformly bounded.
\end{lemma}

\begin{proof}
The linear term can change the argument of the numerator in
\eqref{unitnorm} even when it preserves its modulus. We retain this
term when squaring. Write
\[
 t=\eps B,\quad e=(\bar a-\chi)t w,\quad
 Y=Y_1w+Y_2w^2,\quad R_0=1-a^2w,\quad D_F=1+|F|^2 .
\]
Introduce the two polynomials
\[
 \mathcal U=u_2+A_1w+A_2w^2,\qquad
 \mathcal V=v_2+T_1w+T_2w^2 .
\]
Equations \eqref{Bder} and \eqref{chooseframe} give
\begin{align}
 V-\chi tR&=\eps^2\mathcal V+O(\eps^3),\label{subV}\\
 U+\bar w R\overline{\chi t}
    &=D_F+e-\bar e+\frac{e^2-|e|^2}{D}
        +\eps^2(\mathcal U+\bar aY-a\bar Y)+O(\eps^3).
                                                       \label{subU}
\end{align}
For \eqref{subV} the mixed derivative term is $d_1w$ at order two
and $-2atw^2$ in $R$ produces $d_2w^2$. For \eqref{subU},
the mixed term from differentiating $Bw$ in $U$ is
$\overline{\chi B}(a^2 B_a+B_{\bar a})w$. The contribution
$-2a\overline\chi |B|^2 w$ from $\bar wR\overline{\chi t}$
reduces it to $l_1w$. The remaining scalar and second-harmonic
terms use
\[
 (1+2sk-sk^2)DP=|B|^2-|\bar a-\chi|^2|B|^2/D,\qquad
 \eps^2 l_2w^2=-e^2/D .
\]

Insert \eqref{subV} into \eqref{unitnorm} and use \eqref{subU}.
The additional quadratic coefficient inside the modulus is
$\bar w(R_0/\overline{R_0})\overline{\mathcal V}$.
Its real part plus $\Real\mathcal U$ vanishes, since
\[
 \mathcal U=(\bar a^2-w)(v_2-A_2w),\qquad
 \mathcal V=(1-a^2w)(v_2-A_2w)
\]
by \eqref{eq2}. In particular
$w\overline{R_0}\mathcal V/R_0=-\mathcal U$. Finally
$2\Real(e^2-|e|^2)+|e-\bar e|^2=0$.
As $D_F=D+O(\eps)$, the squared modulus is
$D_F^2+O(\eps^3)$. All divisions are uniform under the stated
bounds, because $|R_0|\ge1-|a|^2$. This proves the lemma.
\end{proof}

\section{The radial equations and the area formula}\label{ode}

We now choose the speeds. There are two fixed inner regions, followed
by finitely many narrow annuli. Their role is to reduce the amplitude
before joining the round surface. The estimates below are uniform in
the number $J$ of these annuli. We use $J$ as an integer from now on.

\subsection{The choice of annuli}
Let $J\ge1$, $\alpha=1/4$ and
\[
 b_*=\frac{199}{200},\qquad b_j=b_*-\frac{2^{-j}}{200}
                       \quad(0\le j\le J).
\]
On the disk $0\le s\le b_J$ use
\begin{equation}\label{speeds}
 \nu=0\quad(s<\alpha),\qquad
 \nu=\tfrac14\quad(\alpha<s<b_0),\qquad
 \nu_j=-5\cdot2^j\quad(b_j<s<b_{j+1}).
\end{equation}
The continuous solution of \eqref{Bchoice} with $P(0)=1$ has the
form $P=c_\nu h^2(s/h^2)^\nu$ on each region. In particular
\[
 P(\alpha)=9/16,\qquad
 P(b_0)=10^{-4}\,22275^{1/4}<13/10^4 ,
\]
\[
 P(b_j)\le P(b_0)\tau^j,\qquad \tau=e^{-5/2}<1/12 .
\]
Indeed $k\ge1000\cdot2^j$ on the $j$th outer annulus, of width
$2^{-j}/400$ in $s$. The last numerical inequality follows by
summing the exponential series through degree six.

Let $J_+$ and $J_-$ be the sums of the positive and absolute
negative jumps of $\nu$, each weighted by $P$ at the jump. Thus
\begin{equation}\label{jumps}
 J_+=P(\alpha)/4,\qquad
 J_-=\tfrac{21}{4}P(b_0)+\sum_{j=1}^{J-1}5\cdot 2^{j-1}P(b_j).
\end{equation}
The estimate that will leave room for all joining costs is
\begin{equation}\label{margin}
 J_-<\frac{13}{10^4}\left(\frac{21}{4}+\frac{5\tau}{1-2\tau}\right)
 <\frac{13}{10^4}\frac{23}{4},\qquad
 2J_+-4J_->\frac{5027}{20000}>\frac14 .
\end{equation}

\subsection{Solving for the corrections}
We require continuity of the sheet formulas across interfaces when
$a$ and $\beta$ are used as independent arguments. A derivative on
a sheet is always taken along $\beta=\beta_0+\nu\theta$. Define
\[
 \mathcal L Y=D(Y_{\bar a}-a^2Y_a)+2saY .
\]
Equations \eqref{eq2} reduce, in this order, to
\begin{equation}\label{system}
  \mathcal L Y_2=a^2l_2-d_2,\qquad
  \mathcal L Y_1=a^2l_1-d_1-(1-s^2)A_2 .
\end{equation}
By \eqref{Bder},
\[
 l_1=-2a^2 kDP(1+sk),\qquad
 d_1=k\bar a^2 B^2(2-k(1+s^2))/D .
\]
The mode $y(\varrho)e^{im\theta+in\beta}$ maps under $\mathcal L$
to the mode $(m+1,n)$ with coefficient
\begin{equation}\label{radial}
 \frac{Dh}{2}\frac{\dif y}{\dif\varrho}+
 \left(2s\varrho-\frac{D^2 p}{2\varrho}\right)y,
 \qquad p=m+n\nu.
\end{equation}
Consequently we take
\begin{equation}\label{modes}
 Y_2=y_2(\varrho)e^{-i\theta+2i\beta},\qquad
 Y_1=a^3 g(s)+y_1(\varrho)e^{-3i\theta+2i\beta}.
\end{equation}
In fact the first right side of \eqref{system} has index $(0,2)$
and the second has indices $(4,0)$ and $(-2,2)$. The real function
$g$ is the continuous, piecewise smooth solution of
\begin{equation}\label{gODE}
 Dhg'-(3+s)g=-2kDP(1+sk),\qquad g(b_J)=0 .
\end{equation}
For each of the other two modes, a positive homogeneous solution
of \eqref{radial} is
$H_p=\varrho^p h^{1-p}D$. Join multiples of these solutions
continuously across the interfaces, writing the result as $H$.
For forcing $r(\varrho)$ the required coefficient is
\begin{equation}\label{varconst}
 y(\varrho)=H(\varrho)\int_0^\varrho
   \frac{2r(t)}{(1+t^2)(1-t^2)H(t)}\dd t .
\end{equation}
In particular \eqref{modes} is continuous in the independent
arguments at every interface. At zero the forcing for $y_2$ is
$\varrho^2$ times an analytic function of $s$, since
$B=(1-s^2)e^{i\beta_0}$ there. With $p=-1$,
\eqref{varconst} gives $\varrho^3$ times an analytic function of $s$.
It follows that the forcing for $y_1$ has the same order and parity
as that for $y_2$. With $p=-3$ the solution again has a factor
$\varrho^3$ times an analytic function of $s$. Since
$\varrho^3 e^{-i\theta}=s\bar a$ and
$\varrho^3 e^{-3i\theta}=\bar a^3$, both modes are smooth in
Cartesian coordinates at the center.
Equation \eqref{gODE} is regular there.

\begin{lemma}\label{uniform}
The hypotheses for uniformity in Lemma~\ref{jet} hold independently
of $J$. On the $j$th outer annulus
\[
 |B|\le C\tau^{j/2},\qquad |Y_1|+|Y_2|\le C(2\tau)^j .
\]
These bounds also hold for derivatives in $\beta$ and $\theta$
with the other argument fixed. First sheet derivatives are bounded
by $C2^j\tau^{j/2}$ for $B$ and $C(4\tau)^j$ for $Y_1,Y_2$.
\end{lemma}
\begin{proof}
The bounds for $B$ and $\chi B$ follow from $|k|\le C2^j$
and \eqref{Bder}. Thus $l_i,d_i=O(4^jP)$ on this annulus.
For $m=-1,-3$ the continuous homogeneous factor in
\eqref{varconst} can be written
\[
                 H=P\,s^{m/2}h^{-1-m}D .
\]
Indeed $p=m+2\nu$. On $[b_0,b_*]$ the factor multiplying $P$
has bounded derivative and is bounded above and away from zero.
For $y_2$ it follows that $\dif(y_2/H)/\dif s=O(4^j)$.
Summing over the preceding widths $2^{-i}/400$ gives
$y_2=O(2^jP)$ and then $\dif y_2/\dif s=O(4^jP)$.
The angular frequency on a sheet is $O(2^j)$, so $A_2=O(4^jP)$.
This gives the same estimates for $y_1$. The two forward solutions
on the fixed inner regions are independent of $J$.

For $g$ the homogeneous factor and its inverse are bounded on
$[0,b_*]$. Integrate \eqref{gODE} backwards. On annulus $j$ this
bounds $|g|$ by $C\sum_{i\ge j}2^i\tau^i\le C'(2\tau)^j$
and $|g'|$ by $C(4\tau)^j$. It also gives uniform bounds inside.
The independent angular derivatives in \eqref{modes} cost only
fixed frequencies. Finally the coefficients of \eqref{chooseframe}
are bounded by these same estimates, using $4\tau<1$.
\end{proof}

\subsection{Averaging over the phases}
Fix a positive multiple $q$ of four and take $q$ sheets with
$\beta_0=2\pi l/q$, $0\le l<q$, on each region. Denote their
arithmetic mean at fixed $a$ by angle brackets. This kills the first
and second nonconstant phase modes. Increase lengths in the metric
of Lemma~\ref{jet} by a factor $1+C_0\eps^3$, with $C_0$ fixed and
large enough that all profile differentials have norm at most one.
This is possible uniformly by Lemma~\ref{uniform}. We compute the
mean area of these metrics, keeping all terms through order two.

The zero phase mode of $T_1$ is $Da^4g'$. Since
$\av{A_2}=0$, equation \eqref{eq2} yields
$\av{A_1}=Da^2g'$ away from zero and by continuity at zero.
Thus $\av{u_2}=-Ds^2g'$ by \eqref{chooseframe}.
With $L=a^2\overline{\chi B}$ one has
\[
 \av L=\av{L^2}=0,\qquad
 |L|^2=s^3k^2D^2P,\qquad |\chi B|^2=sk^2D^2P .
\]
In the expansion of $D^2/(|u|^2-|v|^2)$ the quadratic coefficient
after averaging is
\[
 \frac{|L|^2+|\chi B|^2}{D^2}
       -2(1+2sk-sk^2)P+2s^2g' .
\]
Indeed $\av{(L+\bar L)^2}=2|L|^2$ and the denominator
contributes $-|L|^2+|\chi B|^2$. As round area is $2\dd s\dd\theta/D^2$,
the normalized cost of the sheets up to $b_J$ equals
\begin{equation}\label{sheetcost}
 4\pi\int_0^{b_J}\frac{\dd s}{D^2}
       +4\pi\eps^2\int_0^{b_J} I(s)\dd s + O(\eps^3),
 \qquad
 I(s)=\frac{[(3s+s^3)k^2-4sk-2]P+2s^2g'}{D^2}.
\end{equation}

The choice of corrections makes this integral depend on the jumps.
On each open interval of constant speed we claim
\begin{equation}\label{deriv}
 I(s)=3\nu P'(s)+
         \left(\frac{2s^3g}{D^2}-\frac{2sP}{D}\right)' .
\end{equation}
In fact \eqref{gODE} gives
\[
 \frac{2s^2g'}{D^2}-\left(\frac{2s^3g}{D^2}\right)'
 =\frac{2s^2}{D^3}\big(Dhg'-(3+s)g\big)
 =-\frac{4s^2 kP(1+sk)}{D^2}.
\]
The remaining numerator in \eqref{sheetcost} becomes
$[3s(1-s^2)k^2-4sDk-2]P$, which is
$D^2(3\nu P'-(2sP/D)')$ by $hk=2-\nu D/s$.
This proves \eqref{deriv}. The primitive in parentheses is continuous
across every seam. Summing and using $g(b_J)=0$ gives
\begin{equation}\label{signedjumps}
 \int_0^{b_J}I(s)\dd s
   =-3(J_+-J_-)+3\nu_{J-1}P(b_J)-\frac{2b_JP(b_J)}{1+b_J}
   \le-3(J_+-J_-).
\end{equation}
Both endpoint terms have favorable sign. No limiting surface at
$b_*$ is used.

\section{Rotating roots and the cost of periodic labels}\label{grl}

We explain the role of the angular period in \eqref{deriv}.
Decomposition of a multiple-valued map on a circle into cycles is
classical \cite[Proposition 1.5]{DLS}. Here we also consider a
different labeling problem. One may add as many periodic labels as
desired, each free to leave the prescribed set of values provided the
others still cover it. Every label contributes to the energy. We call
such a family a \emph{redundant lift}. The variational geometry of
redundant lifts (GRL) in this example concerns the cost of making
all labels periodic.

For $0<s<1$, an integer $d\ge1$ and a complex Lipschitz loop of
period $2\pi d$ put
\[
 \mathcal Q_{s,d}(Y)=\frac{1}{2\pi d}
 \int_0^{2\pi d}
 \frac{(1+s)|Y'|^2-2s\operatorname{Im}(\bar Y Y')}{s(1-s)}\dd\theta .
\]
For the amplitude $Y=B/D=\sqrt P\,e^{i(\beta_0+\nu\theta)}$,
where $d\nu$ is integral, this functional equals
$-\nu kP=\nu P'$. Thus three times this value is exactly the first
term of \eqref{deriv}. On the middle annulus the unordered set of
phases is the rotating-root configuration
\[
 F_{q,q/4}\big(\theta/(2\pi)\big),\qquad
 F_{q,r}(t)=\{z\in\C:z^q=e^{2\pi i r t}\},\quad r\in\Z.
\]
One circuit takes $l$ to $l+q/4$ modulo $q$. Each cycle has length
four and
\begin{equation}\label{rotating}
 \mathcal Q_{s,4}\big(\sqrt P\,e^{i(\beta_0+\theta/4)}\big)
             =\frac{P(1-7s)}{16s(1-s)}<0 \qquad(\alpha<s<b_0).
\end{equation}

\begin{proposition}[Redundant lifts of the rotating roots]\label{labels}
Fix $s$ in the middle annulus. Suppose that $m$ Lipschitz loops
$u_j\colon\T\to\C$ cover
$\sqrt P\,F_{q,q/4}(\theta/(2\pi))$ at every $\theta$.
Then $m>q$ and
\begin{equation}\label{labelbound}
 \sum_{j=1}^m\mathcal Q_{s,1}(u_j)
 \ \ge\ \frac{P}{s}
  \left(\frac q{16}
   +\frac{m^2}{\pi^2(m-q)}\sin^2\frac{\pi q}{4m}\right).
\end{equation}
\end{proposition}
\begin{proof}
On a periodic label all Fourier frequencies $n$ are integers.
The inequality
$(1+s)n^2-2sn\ge(1-s)n^2$ follows from $n(n-1)\ge0$.
Parseval bounds the left side below by $1/s$ times the sum of
the mean squared speeds.

At each angle assign each prescribed value to the least index
providing it. The indices are distinct and the assignments measurable.
On the set $A_j$ where $u_j$ is assigned, $u_j'=iu_j/4$
almost everywhere. Indeed agreement with
a smooth branch implies agreement of derivatives at almost every
density point of the agreement set. Write $a_j=|A_j|/(2\pi)$,
so $\sum_j a_j=q$. The assigned speeds contribute $qP/16$.

To charge the rest, start the period of a label with $a_j>0$ at
an assigned time and put
\[
        w_j(\theta)=u_j(\theta)
        \exp\left(-\frac{i}4\int_0^\theta\ind_{A_j}(t)\dd t\right).
\]
This curve is stationary almost everywhere on $A_j$, and has
speed $|u_j'|$ elsewhere. Its endpoints are separated by
$2\sqrt P\sin(\pi a_j/4)$. In particular $a_j=1$ is impossible.
Cauchy--Schwarz yields
\[
 \frac1{2\pi}\int_{A_j^c}|u_j'|^2\dd\theta
       \ge\frac{P}{\pi^2}\frac{\sin^2(\pi a_j/4)}{1-a_j}.
\]
This also holds when $a_j=0$. Both factors in
$\sin^2(\pi a/4)(1-a)^{-1}$ are nonnegative, increasing and convex
on $[0,1)$. Jensen's inequality gives \eqref{labelbound}.
\end{proof}

The comparison between \eqref{rotating} and \eqref{labelbound}
concerns the angular functional in this perturbation. Periodic labels
cannot reproduce its negative value even with surplus labels.
We make no assumption that the level sets of an arbitrary
one-boundary filling admit such a labeling.

\section{Joining the sheets}\label{assembly}

We finish the construction of Theorem~\ref{B}. All pieces are
oriented parameter domains mapped into $\X$. Take their image
currents with the indicated signs, including $q$ copies of the
round outer annulus, and divide the sum by $q$. We call area divided
by $q$ the normalized area. The number of regions and the denominator
are finite for each construction.

\subsection{The boundary at a change of speed}
Orient the sheets by increasing $(s,\theta)$, using Cartesian disks
at the center. The two sides of each angular cut cancel after the
permutation $l\mapsto l+q\nu$ modulo $q$. At an interface $s=c$
write $\nu_-,\nu_+$ for the inner and outer speeds,
$\delta=\nu_+-\nu_-$ and $N=q|\delta|$. By \eqref{speeds}, $N$
is a positive integer. The two phase sets agree at
$\theta_j=2\pi j/N$, $0\le j\le N$. At $s=c$ the formulas for
$\Phi(F)$ in the independent variables $(\theta,\beta)$ agree
on both sides by continuity of \eqref{modes}.

For each $j<N$ and each phase $\beta'$ at $\theta_j$, take
the oriented triangle $[A,B,C]$ in the $(\theta,\beta)$ plane with
\[
 A=(\theta_j,\beta'),\quad
 B=(\theta_{j+1},\beta'+2\pi\nu_+/N),\quad
 C=(\theta_{j+1},\beta'+2\pi\nu_-/N).
\]
Use any lift of $\beta'$ and map the triangle by \eqref{sheet} at
$s=c$. The inner sheet ends in the positive angular direction and the
outer sheet starts in the negative direction. Thus $A B$ cancels
the outer arc and $C A$ cancels the inner arc. At $\theta_{j+1}$
the $q$ remaining edges $B C$ start at equally spaced phases, with
increments $-\sgn(\delta)\,2\pi/q$. Together they give exactly
$-\sgn(\delta)$ times the increasing phase circle, including at
$\theta_N=2\pi$.

At each of these $N$ right endpoints attach one unit disk of
orientation $\sgn(\delta)$. In \eqref{sheet}, \eqref{Bchoice} and
\eqref{modes} keep $a$ fixed there and replace $e^{i\beta}$
by the disk coordinate $\xi$ and $e^{2i\beta}$ by $\xi^2$.
The boundary of this disk cancels the remaining circle. Figure~\ref{phasefig} shows the first
interface in the case of four sheets. The angular
estimate after \eqref{sheet} applies to both kinds of joining piece
by Lemma~\ref{uniform}.

\begin{figure}[tb]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(340,127)
 \small
 \put(45,18){\line(1,0){120}}
 \put(45,38){\line(1,0){120}}
 \put(45,58){\line(1,0){120}}
 \put(45,78){\line(1,0){120}}
 \put(45,18){\line(6,1){120}}
 \put(45,38){\line(6,1){120}}
 \put(45,58){\line(6,1){120}}
 \put(45,78){\line(6,1){120}}
 \put(101,78){\vector(-1,0){5}}
 \qbezier(105,88)(101.81,88.89)(98.62,89.78)
 \qbezier(105,88)(102.27,86.13)(99.54,84.25)
 \put(39,78){\makebox(0,0)[r]{$A$}}
 \put(172,98){\makebox(0,0)[l]{$B$}}
 \put(172,78){\makebox(0,0)[l]{$C$}}
 \put(45,6){\makebox(0,0){$0$}}
 \put(165,6){\makebox(0,0){$2\pi$}}
 \put(105,6){\makebox(0,0){$\theta$}}
 \put(105,114){\makebox(0,0){\footnotesize Lifted phases}}
 \put(272,114){\makebox(0,0){\footnotesize Phase disk}}
 \linethickness{0.63pt}
 \qbezier(309,57)(309,64.36)(306.18,71.16)
 \qbezier(306.18,71.16)(303.37,77.96)(298.16,83.16)
 \qbezier(298.16,83.16)(292.96,88.37)(286.16,91.18)
 \qbezier(286.16,91.18)(279.36,94)(272,94)
 \qbezier(272,94)(264.64,94)(257.84,91.18)
 \qbezier(257.84,91.18)(251.04,88.37)(245.84,83.16)
 \qbezier(245.84,83.16)(240.63,77.96)(237.82,71.16)
 \qbezier(237.82,71.16)(235,64.36)(235,57)
 \qbezier(235,57)(235,49.64)(237.82,42.84)
 \qbezier(237.82,42.84)(240.63,36.04)(245.84,30.84)
 \qbezier(245.84,30.84)(251.04,25.63)(257.84,22.82)
 \qbezier(257.84,22.82)(264.64,20)(272,20)
 \qbezier(272,20)(279.36,20)(286.16,22.82)
 \qbezier(286.16,22.82)(292.96,25.63)(298.16,30.84)
 \qbezier(298.16,30.84)(303.37,36.04)(306.18,42.84)
 \qbezier(306.18,42.84)(309,49.64)(309,57)
 \put(272,57){\makebox(0,0){$\xi$}}
 \put(316,57){\makebox(0,0)[l]{$1$}}
 \put(272,102){\makebox(0,0){$i$}}
 \put(228,57){\makebox(0,0)[r]{$-1$}}
 \put(272,10){\makebox(0,0){$-i$}}
 \color{links}
 \linethickness{0.9pt}
 \put(165,98){\line(0,-1){80}}
 \multiput(165,98)(0,-20){4}{\vector(0,-1){12}}
 \multiput(165,98)(0,-20){5}{\circle*{3}}
 \multiput(45,18)(0,20){4}{\circle*{3}}
 \put(309,57){\circle*{3}}
 \put(272,94){\circle*{3}}
 \put(235,57){\circle*{3}}
 \put(272,20){\circle*{3}}
 \qbezier(298.16,83.16)(299.29,80.05)(300.43,76.94)
 \qbezier(298.16,83.16)(301.27,82.03)(304.39,80.9)
 \qbezier(245.84,83.16)(248.95,84.29)(252.06,85.43)
 \qbezier(245.84,83.16)(246.97,86.27)(248.1,89.39)
 \qbezier(245.84,30.84)(244.71,33.95)(243.57,37.06)
 \qbezier(245.84,30.84)(242.73,31.97)(239.61,33.1)
 \qbezier(298.16,30.84)(295.05,29.71)(291.94,28.57)
 \qbezier(298.16,30.84)(297.03,27.73)(295.9,24.61)
\end{picture}
\caption{The first change of speed with $q=4$. The four vertical
edges run through one turn in the decreasing phase direction. The
positively oriented disk fills these edges with opposite orientation.}
\label{phasefig}
\end{figure}

\subsection{Area of the joining pieces}
Let $L_c=1$ at $\alpha$ and $L_c=\tau^{j/2}$ at $b_j$.
By Lemma~\ref{uniform}, on an interface
\[
       \norm{\partial_\theta\Phi}_\infty\le C,\qquad
       \norm{\partial_\beta\Phi}_\infty\le C\eps L_c .
\]
Thus $2C^2(\dif\theta^2+\eps^2 L_c^2\dd\beta^2)$ dominates all
profile differentials there. The sum of the Euclidean triangle
areas at this interface is $qN(2\pi/N)(2\pi/q)/2=2\pi^2$.
As $\sum_c L_c$ is bounded, all triangles together cost
$O(\eps/q)$ in normalized area.

The disk map has Lipschitz bound
\[
 \frac{2}{1+|F|^2}\big(\eps D\sqrt{P(c)}+O(\eps^2 L_c)\big)
      \le 2\eps\sqrt{P(c)}+C\eps^2 L_c
\]
pointwise in the anchor, since $|F-a|\le C\eps L_c$.
Give the disk the Euclidean metric with lengths multiplied by
the last upper bound. Its area is at most
$4\pi\eps^2P(c)+O(\eps^3 L_c^2)$. Since
$\sum_c|\delta|L_c^2$ is uniformly bounded by a geometric series,
the normalized area of all these disks is at most
\begin{equation}\label{diskcost}
           4\pi\eps^2(J_++J_-)+O(\eps^3).
\end{equation}
The absolute jumps enter here, whereas \eqref{signedjumps}
involves their signed sum.

\subsection{The outer boundary}
The last speed $\nu_{J-1}$ is integral. The boundary at $s=b_J$
therefore consists of $q$ closed loops $f_l(\theta)$, all positively
oriented. Let $f_*(\theta)$ be the corresponding round loop.
Interpolate by $(1-t)f_l+t f_*$ on each cylinder
$[0,1]\times\T$, oriented by $\dif t\wedge\dif\theta$.
Convexity ensures membership in $\X$. The $\theta$ derivatives
are bounded and $\norm{f_l-f_*}_\infty\le C\eps\tau^{J/2}$
by the estimates on the last annulus, increasing $C$ by a fixed
factor. The same diagonal metric estimate as above gives normalized
area $O(\eps\tau^{J/2})$. Finally attach one round annulus
$b_J\le s\le1$ to each cylinder. The resulting boundary before
division is $q\Gamma$.

Combining \eqref{sheetcost}, \eqref{signedjumps}, \eqref{diskcost}
and the other costs gives the normalized area bound
\begin{equation}\label{totalcost}
 2\pi-4\pi\eps^2(2J_+-4J_-)
             +O(\eps^3+\eps/q+\eps\tau^{J/2}).
\end{equation}
For example take
$J=\lceil4\log_{12}(1/\eps)\rceil$ and
$q=4\lceil\eps^{-2}\rceil$. All error terms are then $O(\eps^3)$.
The strict margin in \eqref{margin} proves the claimed mass bound,
since each piece metric bounds the metric differential and cancellation
can only decrease mass. For any fixed sufficiently small $\eps$ the
same estimate works for every larger multiple of four.

Each modified image lies within $C\eps$ of the round point with
the same base coordinate. These base points have $s\le b_*$, so
the distance of their round profiles from the rim is at least
$\pi/2-2\arctan\sqrt{b_*}>0$. Take $r_*$ to be half this number.
For sufficiently small $\eps$ the only contributions in the open
ambient $r_*$-neighborhood of the rim are the prescribed round annuli.

\subsection{The size of the variation}
Write $T=T_\eps$. From $h(T)\le C\eps$, \eqref{negative} and
Lemma~\ref{flatlemma} we obtain
$\D(T)\asymp\eps^2$ and $\F(T-S)\le C\eps$. To bound the latter
from below, consider the complex moments
\[
       p(f)=2\E_\psi e^{i\psi}\sin f_\psi,\qquad
       m_3(f)=\E_\psi e^{3i\psi}\sin f_\psi .
\]
They have Lipschitz constants at most two and one. On the hemisphere
$p=2a/(1+|a|^2)$ and $m_3=0$. In particular $p\push S$ is
the oriented unit disk, and $p\push T=p\push S$ by degree.

On the inner disks at $a=0$ we have, exactly,
$m_3=\eps e^{i\beta_0}/(1+\eps^2)$. More generally, at fixed $J$ and phase the first variation
of $\sin\Phi(F)_\psi$ at $\eps=0$ is
\[
     \frac{(\zeta^3-\bar a^2\zeta)B+
               \overline{(\zeta^3-\bar a^2\zeta)B}}{D^2}.
\]
Thus $m_3=\eps B/D^2+O(\eps^2)$ on the inner disks,
uniformly in $J$ and phase by Lemma~\ref{uniform}. For some fixed small $d>0$, every point of $\spt T$ with
$|p|\le d$ has $|m_3|\ge\eps/2$. Indeed the entire finite union
of piece images is compact, and $p$ differs by $O(\eps)$ from
its value at the base point. Hence all such points come from
inner disks with $|a|$ small.

Choose a nonnegative nonzero smooth function $\varphi$ supported
in $|p|<d$, and set
$l(f)=\varphi(p(f))\min\{|m_3(f)|,\eps/2\}$.
Writing $p=(p_1,p_2)$, we have
\[
 (T-S)(l,p_1,p_2)=\frac{\eps}{2}\int_{\R^2}\varphi(z)\dd z .
\]
The test has uniformly bounded Lipschitz constants. Equation
\eqref{flat-test} proves the reverse bound, completing the proof
of Theorem~\ref{B}.

\subsection{Smooth realization}
\begin{proof}[Proof of Corollary~\ref{smooth}]
Work first with one sufficiently large multiple $q$ of four in
\eqref{totalcost}. Use the parameter domains as abstract pieces,
identifying only the paired edges described above. Make the angular
cuts into annuli by the indicated permutations. Attach the two
sheet sides of every triangle to the two corresponding sheet arcs,
and the $q$ remaining edges at each right endpoint to successive
arcs of a separate disk. All the edge pairings reverse the induced
orientations, and all profile maps agree across paired edges.

For clarity, at a partition angle and a common phase the link goes
from the inner sheet through the outgoing triangle to the outer
sheet, then through an incoming corner at $B$, the disk sector and
an incoming corner at $C$ back to the inner sheet. The two incoming
corners belong to the two successive phase arcs at that vertex.
These sectors exhaust the link. Thus the gluing gives a surface.
At each interface one disk with its $q$ incident triangles meets
all sheet traces on both sides. Every component of either adjoining
region carries one of those traces. This gives connectedness.
The $q$ outer annuli give the only boundary components, all with
increasing longitude and the unit round metric.

For fixed $\eps,q,J$ this is a finite gluing of smooth pieces with
corners. We recall why the metric can be smoothed while retaining
all distance inequalities. Use collars of paired edge interiors
with a common edge parameter. At a vertex use smooth sector charts
on the pieces, with the prescribed edge parameters, and rescale the
angles to fill a disk. At a seam vertex take radial parameters given by absolute longitude
displacement on the sheet arcs and absolute phase displacement on
the disk arcs. For a half-disk these are the two sides of a smooth
boundary coordinate. At triangle corners the two prescribed edge
parameters can be straightened independently. Subdividing sectors
if necessary, the angular maps can be chosen linear near each edge
in polar angle. These charts are piecewise bi-Lipschitz with
piecewise bi-Lipschitz inverses. Away from the vertices the edge
collars may be chosen to agree with the resulting transverse
coordinates near their ends, by interpolation of inward transverse
vector fields. This gives a smooth structure in which the metrics
on the pieces are smooth in their interiors and bounded above by a
fixed multiple of a smooth background metric.

Use that large multiple near the internal edges and vertices. Blend
it into the original metrics by smooth cutoffs on the piece interiors.
The resulting metric dominates the old ones and its extra area tends
to zero with the background area of the chosen neighborhood. Leave
a neighborhood of the exterior boundary round. Each profile coordinate
is locally Lipschitz, with differential of norm at most one almost
everywhere for the smooth metric. It is therefore nonexpanding for
the length distance, by mollification on small coordinate balls with
arbitrarily small metric distortion and subdivision of paths. This
also holds up to the boundary by continuity. Taking the supremum
over anchors gives the asserted distance inequality, since the
boundary maps are the same isometric parametrization of $\mathcal C$.
By \eqref{margin} and \eqref{totalcost} the smoothing cost can be
chosen so that the resulting area is strictly less than $2\pi q$.

Finally let $a_n$ denote the infimum of areas in Corollary~\ref{smooth}
with $n$ boundary circles and the stated distance requirement.
Then $a_{p+q}\le a_p+a_q$. To see this, map both surfaces to $\X$
using the extension in Section~\ref{prelim} from their boundary
traces. In a small interior coordinate disk of each surface,
precompose with a radial map collapsing the concentric half-disk to
its center and equal to the identity at the outer circle. Such maps
have uniformly bounded Lipschitz constants by dilation. Enlarge the
metric on the disks by a fixed sufficient factor, tapering just
outside, at arbitrarily small area cost. Excise smaller disks from
the constant regions and join the circles by an oriented cylinder
mapped linearly between the two constant profiles. The metric
$(1+\pi)^2\dd t^2+\delta^2\dd\theta^2$ on $[0,1]\times\T$ suffices,
at cost tending to zero as $\delta\downarrow0$. Smooth from above
as before. This proves subadditivity. The hemisphere gives
$a_1\le2\pi$, and the construction gives $a_q<2\pi q$ for one $q$.
Putting $\sigma=2\pi q-a_q>0$ gives
$a_n\le 2\pi n-\lfloor n/q\rfloor\sigma$. For $n\ge2q$ we may
take $\eta=\sigma/(4q)$, leaving room to approximate the infimum.
\end{proof}

\section*{AI USE DECLARATION}
OpenAI's ChatGPT and Codex were used extensively in developing the
mathematics and writing this paper. Their contributions include the
angular moment method and Jacobian estimates in Section~\ref{proj},
the Hilbert transform identity and weighted argument in
Section~\ref{scalar}, the signed-fiber and transport proofs in
Sections~\ref{int} and \ref{transport}, the second-order construction
and cost calculation in Sections~\ref{ansatz} and \ref{ode}, the
rotating-root comparison in Section~\ref{grl}, and the assembly and
smooth realization in Section~\ref{assembly}. They were also used to
search for prior work, check algebra, test proof steps and prepare
the text. The proofs in the paper do not rely on numerical experiments
or machine-generated certificates.


\begin{thebibliography}{99}

\bibitem{AK}
L. Ambrosio and B. Kirchheim,
\emph{Currents in metric spaces},
Acta Math. \textbf{185} (2000), 1--80.
\dlink{10.1007/BF02392711}.

\bibitem{BCIK}
V. Bangert, C. Croke, S. Ivanov and M. Katz,
\emph{Filling area conjecture and ovalless real hyperelliptic surfaces},
Geom. Funct. Anal. \textbf{15} (2005), 577--597.
\dlink{10.1007/s00039-005-0517-8}.

\bibitem{BI}
D. Burago and S. Ivanov,
\emph{Boundary rigidity and filling volume minimality of metrics
close to a flat one}, Ann. of Math. (2) \textbf{171} (2010), 1183--1211.
\dlink{10.4007/annals.2010.171.1183}.

\bibitem{DLS}
C. De Lellis and E. N. Spadaro,
\emph{$Q$-valued functions revisited},
Mem. Amer. Math. Soc. \textbf{211} (2011), no.~991, 79 pp.
\dlink{10.1090/S0065-9266-10-00607-1}.

\bibitem{Gro}
M. Gromov, \emph{Filling Riemannian manifolds},
J. Differential Geom. \textbf{18} (1983), 1--147.
\dlink{10.4310/jdg/1214509283}.

\bibitem{Iv}
S. V. Ivanov, \emph{Volumes and areas of Lipschitz metrics},
St. Petersburg Math. J. \textbf{20} (2009), 381--405.
\dlink{10.1090/S1061-0022-09-01053-X}.

\bibitem{Kir}
B. Kirchheim, \emph{Rectifiable metric spaces: local structure
and regularity of the Hausdorff measure},
Proc. Amer. Math. Soc. \textbf{121} (1994), 113--123.
\dlink{10.1090/S0002-9939-1994-1189747-7}.

\bibitem{PW}
Q. Peng and P. Wu,
\emph{Rational fillings of round spheres below hemisphere volume
in all dimensions}, preprint, version 2.1.0 (2026), 24 pp.
\dlink{10.5281/zenodo.25225595}.

\bibitem{Pu}
P. M. Pu, \emph{Some inequalities in certain nonorientable Riemannian
manifolds}, Pacific J. Math. \textbf{2} (1952), 55--71.
\dlink{10.2140/pjm.1952.2.55}.

\bibitem{Wen}
S. Wenger, \emph{Isoperimetric inequalities of Euclidean type in
metric spaces}, Geom. Funct. Anal. \textbf{15} (2005), 534--554.
\dlink{10.1007/s00039-005-0515-x}.
Numbering follows
\href{https://arxiv.org/abs/math/0306089}{arXiv:math/0306089}.

\bibitem{ZuRig}
R. Z\"ust, \emph{Lipschitz-volume rigidity of Lipschitz manifolds
among integral currents}, J. Geom. Anal. \textbf{34} (2024), no.~7,
Paper No.~210. \dlink{10.1007/s12220-024-01627-4}.
See \href{https://arxiv.org/abs/2302.07587v2}{arXiv:2302.07587v2}.

\bibitem{Zu}
R. Z\"ust, \emph{The Riemannian hemisphere is almost calibrated in the
injective hull of its boundary}, Calc. Var. Partial Differential
Equations \textbf{64} (2025), no.~9, Paper No.~297.
\dlink{10.1007/s00526-025-03133-z}.
Numbering in the text follows
\href{https://arxiv.org/abs/2104.04498v2}{arXiv:2104.04498v2}.

\end{thebibliography}
\end{document}